\documentclass[11pt]{article}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\begin{document}
\title{Closed-Ball and Boundary-Sphere Classification of Monotone Quartic Rauzy Tiles}
\author{Chunqing Liu \and Chuyu Liu}
\date{December 30, 2026}
\maketitle
\begin{abstract}
We classify the topology of the central Rauzy tile of the substitutions $1\mapsto1^a2$, $2\mapsto1^b3$, $3\mapsto1^c4$, $4\mapsto1$, for every integer triple $a\ge b\ge c\ge1$. Three explicit arithmetic conditions characterize both the closed three-ball property of the entire tile and the two-sphere property of its ambient boundary. On the negative side we construct eventually periodic addresses whose complete sets of sources separate locally. The proof of the positive side has two distinct parts: the identification of the full two-dimensional boundary skeleton, followed by a relative three-dimensional shrinking argument. The unbounded parameter domain is reduced to exact finite certificates by compressing bounded integer carries and by certifying ordered families of affine stopping rules. The two small diagonal parameters are handled by separate arguments, not by the fourteen-neighbour theorem.
\end{abstract}

\section{The classification and its geometric meaning}\label{sec:main}

Let $a\ge b\ge c\ge1$ be integers. We consider the fixed point of the primitive substitution
\begin{equation}\label{eq:substitution}
\sigma_{a,b,c}:\quad 1\longmapsto1^a2,\quad2\longmapsto1^b3,\quad
3\longmapsto1^c4,\quad4\longmapsto1.
\end{equation}
The stable projection of the prefix-count vectors gives the central Rauzy tile $K=K_{a,b,c}$. Equivalently, it is the union of its four letter subtiles, not one chosen subtile. The ambient space is the three-dimensional contracting space of the incidence matrix. We write $\partial K$ for the boundary in this ambient space. These definitions are made precise in Section~\ref{sec:addresses}.

Earlier work on the classical $n$-bonacci family \cite{LiuTetranacci,LiuPentanacci,LiuHexanacci,LiuNbonacci} distinguished the intrinsic closed-ball topology from the ambient boundary and obtained a sharp dimension classification for the single-coefficient-one family. That result includes the Tetranacci anchor, but says nothing about changing the three positive coefficients independently. The present theorem addresses that parameter variation in stable dimension three. In particular the chamber $P$ and the three negative domains below are new mathematical objects of the present argument, not applications of the classical dimension criterion. Our work on pure discrete spectrum for irreducible Pisot substitutions \cite{LiuPisot} and on degree-one recurrent or common-matrix $S$-adic Rauzy coverings \cite{LiuPRICE,LiuCommonMatrix} concerns the distinct problem of spectral and tiling multiplicity. Neither pure discrete spectrum nor degree-one tiling asserts that the entire tile is a ball. We use the precise periodic and aperiodic tiling inputs stated below, and prove the new topological classification separately. Related cubic Rauzy topology is studied by Loridant \cite[Theorem 2.1]{Loridant}.

\begin{theorem}[Complete monotone classification]\label{thm:main}
For every triple in the stated parameter range, the following assertions are equivalent:
\begin{enumerate}[(i)]
\item $K_{a,b,c}\cong\overline{B}^3$.
\item $\partial K_{a,b,c}\cong S^2$.
\item The three conditions
\begin{equation}\label{eq:criterion}
\max(a-b,b-c)>c-3,\qquad 2b-a<2c,\qquad
a=b\ \text{or}\ b>c
\end{equation}
hold simultaneously.
\end{enumerate}
If the conditions fail, there is an explicitly specified eventually periodic address of a point at which the ambient boundary is not a two-manifold and the solid is not a three-manifold with boundary.
\end{theorem}

The following notation distinguishes the three arithmetic obstructions. Put $h=b-c$, $j=a-b$, and $k=c-1$. All sets below are intersected with the integer parameter cone.
\begin{equation}\label{eq:bad}
\begin{split}
W&=\{c\ge3,\quad 0\le h,j\le c-3\},\\
D_2&=\{2b-a\ge2c\},\qquad
D_4=\{a>b=c\},\qquad \mathcal D=W\cup D_2\cup D_4.
\end{split}
\end{equation}
The complement of $\mathcal D$ is the disjoint union of the two points $(1,1,1),(2,2,2)$ and the region
\begin{equation}\label{eq:P}
\begin{split}
P&=\{h\ge1,\quad h\le j+k,\quad \max(h,j)\ge k-1\}\\
 &=\{b>c,\quad 2b-a<2c,\quad
 b\ge2c-2\ \text{or}\ a\ge b+c-2\}.
\end{split}
\end{equation}
Indeed, the first two conditions in \eqref{eq:criterion} are $\max(h,j)\ge k-1$ and $h\le j+k$ by integrality. With $b=c$ the third forces $a=b=c$, and the first permits precisely $c\le2$. This also proves the stated disjoint decomposition.

\begin{theorem}[Geometry on the positive region]\label{thm:geometry}
For every parameter in $P$, the full aperiodic inverse-greedy tiling of the contracting space is carried by an ambient homeomorphism onto the dual-cell tiling of the standard Kuhn tetrahedralization. Every tile has fourteen neighbouring tiles; the nonempty pair, triple and quadruple intersections are respectively closed disks, closed arcs and points. No point lies in five tiles. The sphere boundary has fourteen faces, thirty-six edges and twenty-four vertices.
\end{theorem}
Theorem~\ref{thm:geometry} is not asserted for the two exceptional diagonal parameters. For those parameters we prove intrinsic closed-ball identifications; the ambient boundary sphere conclusion follows from invariance of domain. In particular no general implication from an embedded two-sphere boundary to a filled three-ball is used. The distinction is necessary: examples of self-affine tiles with spherical boundary and wild topology are given in \cite[Section 8.2]{ConnerThuswaldner}.

Some immediate arithmetic consequences are useful. They involve the entire tile and no further topological assumptions.
\begin{corollary}\label{cor:diagonal}
For $1\le c\le m$,
\begin{equation}\label{eq:diagonal}
 K_{m,m,c}\cong\overline B^3
 \quad\Longleftrightarrow\quad c=\lfloor m/2\rfloor+1 .
\end{equation}
Equivalently, for fixed $c\ge2$, the only diagonal sphere and ball cases with $a=b$ are $a=b=2c-2$ and $a=b=2c-1$.
\end{corollary}
\begin{proof}
For $c<m$, \eqref{eq:criterion} becomes $m\ge2c-2$ and $m<2c$, which has precisely the displayed solution. When $c=m$, only $m=1,2$ satisfy the first condition; both obey \eqref{eq:diagonal}.
\end{proof}
\begin{corollary}\label{cor:interval}
For fixed $a\ge b$ and $1\le c<b$, the positive values of $c$ comprise the interval of integers
\begin{equation}\label{eq:interval}
\max\left(1,b-\left\lceil\frac a2\right\rceil+1\right)
\le c\le
\min\left(b-1,\max\left(\left\lfloor\frac b2\right\rfloor+1,a-b+2\right)\right).
\end{equation}
An interval with lower endpoint exceeding the upper endpoint is empty. If $j=a-b$ is fixed and $c\ge j+3$, the ball condition is simply $2c-2\le b\le2c+j-1$.
\end{corollary}
\begin{proof}
Solving $2b-a<2c$ for integral $c$ gives the lower bound. The disjunction in \eqref{eq:P} gives the upper bound. In the fixed-difference case, $j<c-2$ forces $h\ge c-2$, and $h<c+j$ is precisely the stated upper bound.
\end{proof}

The proof has four parts. We first identify the actual digital sources of the central tile in an aperiodic tiling. We give an integer obstruction and rule out all safety-preserving competing addresses on three explicit parameter domains. On $P$, a complete nerve and its parent map yield the sphere boundary without assuming a solid ball. Finally exact finite stopping certificates allow a relative shrinking theorem to act on a tame model rather than the actual tile. In this last argument it is essential that each fixed earlier whole skeleton is respected by later subdivisions.

\section{The actual tile and its digital sources}\label{sec:addresses}

The incidence matrix of \eqref{eq:substitution} and its characteristic polynomial are
\begin{equation}\label{eq:M}
M=\begin{pmatrix}a&b&c&1\\1&0&0&0\\0&1&0&0\\0&0&1&0\end{pmatrix},
\qquad p(X)=X^4-aX^3-bX^2-cX-1.
\end{equation}
The decreasing-positive-coefficient theorem of Frougny and Solomyak \cite{FrougnySolomyak} (see also \cite[Theorem A]{AkiyamaRaoSteiner}) gives a Pisot unit Perron root $a<\beta<a+1$ and the finiteness property on $\mathbb Z[\beta^{-1}]\cap[0,\infty)$. The quotient of $p(X)$ by $X-\beta$ is $X^3+t_1X^2+t_2X+z$, where $z=\beta^{-1}$, $t_2=c/\beta+\beta^{-2}$ and $t_1=b/\beta+c/\beta^2+\beta^{-3}=\beta-a$. The monotone coefficient bounds give $0<z<t_2<t_1<1$. By the strict Enestr\"om--Kakeya bound all three roots of the quotient are inside the unit disk. A nonconstant monic integral factor of $p$ avoiding $\beta$ would therefore have nonzero integral constant coefficient of modulus less than one. Consequently $p$ is irreducible. Let $E^s$ be the three-dimensional stable space, $\pi$ projection onto $E^s$ along the Perron right eigenline, $H=M|_{E^s}$, and $v=\pi e_1$. Here $\pi M=M\pi$ and $\|H^n\|\to0$. The four subtiles are the compact limits of the projected prefix counts classified by their next letters. The standard prefix decomposition reads the following reverse edges, with low powers first.
\begin{equation}\label{eq:edges}
\begin{array}{c|c|l}
\text{letter}&\text{parent letter}&\text{digits}\\\hline
1&1&0,\ldots,a-1\\
1&2&0,\ldots,b-1\\
1&3&0,\ldots,c-1\\
1&4&0\\
2&1&a\\3&2&b\\4&3&c
\end{array}
\end{equation}
Every initial letter is allowed. The value of a digital stream $d$ is
\begin{equation}\label{eq:eval}
\operatorname{ev}(d)=\sum_{r\ge0}d_rH^rv.
\end{equation}
The union of the four subtiles is exactly the set of values of all streams in \eqref{eq:edges}; repeated letter paths with the same numerical stream are identified. Indeed iteration of the substitution gives the finite prefix decomposition; padding by arbitrarily small tails and using finite branching proves the infinite-stream formula.

\subsection{An inverse-greedy tiling}
Use the normalized left eigenvector
\begin{equation}\label{eq:height}
\ell=(1,t_1,t_2,z),\qquad t_1=\beta-a,\quad
t_2=c/\beta+1/\beta^2,\quad z=1/\beta.
\end{equation}
It satisfies $\ell M=\beta\ell$ and $1>t_1>t_2>z>0$. With $t_0=1,t_3=z$ one has
\begin{equation}\label{eq:parry}
\beta t_0=a+t_1,\quad\beta t_1=b+t_2,\quad
\beta t_2=c+t_3,\quad\beta t_3=1.
\end{equation}
Define the lattice section $\Gamma$ and the deterministic parent map by
\begin{equation}\label{eq:parent}
\Gamma=\{w\in\mathbb Z^4:0\le\ell w<1\},\qquad
g(w)=Mw-\lfloor\beta\ell w\rfloor e_1.
\end{equation}
Irreducibility identifies the integer height lattice with $\mathbb Z[\beta]$. Via this identification $g$ is the greedy beta-map. The finiteness property implies that every $w\in\Gamma$ eventually reaches zero. By the aperiodic inverse-greedy tiling theorem of Minervino and Steiner \cite[Theorems 1 and 4]{MinervinoSteiner}, in the unit case under this finiteness hypothesis the contracting-space tiles $T_w$ form a covering by compact regular-closed sets with disjoint interiors. Their relations are
\begin{equation}\label{eq:tiles}
T_w=\bigcup_{g(u)=w}HT_u,\qquad
T_w=\overline{\operatorname{int} T_w}.
\end{equation}
More explicitly, writing $F=\{\sum_{r\ge0}d_rH^rv: d_r\in\{0,\ldots,a\}\}$, the inverse-digit expression is
\begin{equation}\label{eq:tileSeries}
T_w=\pi w+\left\{\sum_{r\ge0}d_rH^rv:
w_0=w,\ w_{r+1}=M^{-1}(w_r+d_re_1)\in\Gamma\right\}\subset\pi w+F .
\end{equation}
The set $F$ is compact. Local finiteness follows directly from \eqref{eq:tileSeries}: if a tile meets a fixed compact set then its projected lattice label is bounded, while $\ell w\in[0,1)$. The map $w\mapsto(\pi w,\ell w)$ is an invertible linear map on the ambient four-dimensional vector space, so only finitely many integer labels can occur. Notice that we use the aperiodic tiling, not a periodic translation family of a single tile.

\begin{lemma}[Exact source identity]\label{lem:identity}
For a finite legal digital head $D=(d_0,\ldots,d_{n-1})$ put
\begin{equation}\label{eq:index}
w_D=M^{-n}\sum_{r<n}d_rM^re_1.
\end{equation}
Then $w_D\in\Gamma$, $g^n(w_D)=0$, and the entire digit cylinder $K_D$ satisfies
\begin{equation}\label{eq:cylinder}
 K=T_0,\qquad K_D=H^nT_{w_D}.
\end{equation}
Distinct numerical heads have distinct labels; these labels exhaust $g^{-n}(0)$.
\end{lemma}
\begin{proof}
Let $I_i=[0,t_{i-1})$ for $1\le i\le4$. The equalities \eqref{eq:parry} decompose each $I_i$ into inverse branches of the greedy map: for $i<4$ the digits $0,\ldots,a_i-1$ have target $I_1$, and the maximal digit $a_i$ has target $I_{i+1}$, with $(a_1,a_2,a_3)=(a,b,c)$. For $i=4$ the sole branch is digit zero with target $I_1$. The inverse branches are $(d+x)/\beta$. Reversing these edges gives precisely \eqref{eq:edges}. A finite legal low-power head therefore has heights
\begin{equation}\label{eq:digitsheight}
x_n=\beta^{-n}\sum_{r<n}d_r\beta^r\in[0,1),\qquad
x_{n+1}=(x_n+d_n)/\beta.
\end{equation}
Conversely a finite inverse-greedy path from zero, when reversed, is a greedy word; the compatible letter paths for all finite prefixes form a finitely branching tree, which yields an infinite legal path. Every finite path extends by zeros because $M$ is unimodular and $\ell M^{-1}w=\ell(w)/\beta$. The numerical head is recovered from its final index by applying $g$ and its unique greedy digit at each step. This proves both directions of the label correspondence. Substitution of \eqref{eq:index} into \eqref{eq:tileSeries} proves \eqref{eq:cylinder}.
\end{proof}

\subsection{Safe differences and environmental incidence}
Let $A$ denote the set of four-dimensional integer vectors whose entries are $0,\pm1$, whose nonzero signs strictly alternate, with the two vectors $\pm e_1$ deleted. Zero is retained. It has 29 elements. A source graph at a point at a fixed level has all distinct labels of cylinders containing that point as vertices; join two labels when their difference lies in $A$. Thus connectivity refers to all cylinders, not only a selected pair of witnesses.
\begin{lemma}[Parent closure]\label{lem:parentclosure}
If $q\in A$, $r=Mq-\delta e_1\in\mathbb Z^4$, and $|\ell r|<1$, then $r\in A$.
\end{lemma}
\begin{proof}
Write $r=(r_1,q_1,q_2,q_3)$. If the tail is zero the height condition gives $r_1=0$. Otherwise let $\epsilon$ be the first nonzero sign of the tail. The alternating sum with strictly decreasing positive weights satisfies $0<\epsilon(t_1q_1+t_2q_2+zq_3)<1$. The integer first coordinate must belong to $\{0,-\epsilon\}$. This preserves alternation and excludes $\pm e_1$.
\end{proof}

\begin{lemma}[Environmental incidence connectivity]\label{lem:env}
At any point of the ambient stable space, the graph of all incident same-level inverse-greedy tiles joined by differences in $A$ is connected.
\end{lemma}
\begin{proof}
The projected positive stepped surface consists of facets $w+F_i$, where $F_i=\{u\in[0,1]^4:u_i=0\}$ and $0\le\ell w<\ell e_i$, projected along the positive Perron direction. It gives a face-to-face locally finite polyhedral tiling. For completeness, let $U=\bigcup_{\ell w\ge0}(w+[0,1]^4)$, where $w$ is integral. It is closed, and increasing in the coordinatewise order, since all coefficients of $\ell$ are positive. Each line parallel to the strictly positive Perron eigenvector meets $U$ in a nonempty proper closed ray. Every boundary point moves into the interior of $U$ under any strictly positive displacement, and the point is outside $U$ under a strictly negative displacement along the line. Thus the boundary has exactly one point on each line. Its lower facets are exactly the listed facets: the cube with bottom $w$ is in $U$ and its neighbour with bottom $w-e_i$ is not. Projection gives a covering with overlaps only along shared lower-dimensional cubical faces; local finiteness follows from bounded projected labels and the facet height band. Two such facets sharing a two-face have bottom labels differing by $0,\pm e_i$, or $e_i-e_j$. Under the height condition these differences lie in $A$. Fix a coarse natural depth $r$. Colour the level-$s$ facets $H^s\pi(w+F_i)$ by $g^{s-r}(w)$ for $s\ge r$. The point $H^s\pi w$ belongs to that coarse tile by \eqref{eq:tileSeries} and \eqref{eq:tiles}; the whole facet lies within
\begin{equation}\label{eq:faceterror}
\varepsilon_s=\|H^s\|\max_i\max_{u\in F_i}\|\pi u\|\longrightarrow0.
\end{equation}
By Lemma~\ref{lem:parentclosure}, adjacent facets have coarse colours differing in $A$. If the coarse incidence graph at $x$ were disconnected, choose a ball about $x$ avoiding the finitely many nearby tiles not containing $x$. Choose two interior points in incident tiles from different graph components, with small closed endpoint balls contained in their respective interiors. This is possible by regular closedness. A smaller ambient ball containing the endpoints still avoids all nonincident coarse tiles with positive margin. For sufficiently fine level the bound \eqref{eq:faceterror} guarantees that the traversed facets have only incident colours and their endpoint facets have the two chosen colours. A generic polygonal path between the endpoints avoids the codimension-at-least-two polyhedral skeleton and crosses only shared two-faces. It cannot change graph component, a contradiction.
\end{proof}

\begin{lemma}[Uniform finiteness of numerical sources]\label{lem:finite}
For fixed parameters, there is a finite bound independent of the point and depth on the number of distinct numerical heads representing that point at a given depth. There are also only finitely many distinct infinite numerical streams representing it.
\end{lemma}
\begin{proof}
If two tiles meet, \eqref{eq:tileSeries} implies $\pi(w-w')\in F-F$ and $|\ell(w-w')|<1$. Invertibility of $(\pi,\ell)$ bounds the finite set of their integer differences. All labels incident at a point lie in a translate of this fixed finite set. Apply this to $H^{-n}x$ and use Lemma~\ref{lem:identity}. If one had more infinite streams than this bound, one finite depth would distinguish a finite selection exceeding the bound, a contradiction.
\end{proof}

\section{Integer carries and the contact dichotomy}\label{sec:integer}
We now treat all address pairs at once, without imposing an upper bound on their periods or on their initial carry amplitudes. Let $q_n$ be the difference of the labels of two numerical heads, in the order reference minus comparison. If the digits at position $n$ are $d_n,e_n$, inversion of \eqref{eq:M} gives
\begin{equation}\label{eq:carry}
q_{n+1}=(q_{n,2},q_{n,3},q_{n,4},
q_{n,1}-aq_{n,2}-bq_{n,3}-cq_{n,4}+d_n-e_n).
\end{equation}
Always $|\ell q_n|<1$ for real heads. If $q_0=0$ and the sequence of carries is bounded, then the two streams represent the same point: their partial value difference is $H^n\pi q_n$, which tends to zero. Conversely, for actual equal-point streams the two tails satisfy \eqref{eq:tileSeries}; the carry differences therefore lie in the fixed finite set of Lemma~\ref{lem:finite}. A carry which has left $A$ cannot return, by taking the contrapositive of Lemma~\ref{lem:parentclosure} in the parent direction.

\subsection{A monotone integer potential}
\begin{lemma}\label{lem:potential}
Write the four shifted coordinates of $q_n$ as successive differences of an integer sequence:
\begin{equation}\label{eq:s}
q_n=(s_{n+1}-s_n,s_{n+2}-s_{n+1},s_{n+3}-s_{n+2},s_{n+4}-s_{n+3}).
\end{equation}
If $|\ell q_n|<1$ and the carries stay bounded, the four-term integer ranges
\begin{equation}\label{eq:ranges}
I_n=[\min_{0\le u<4}s_{n+u},\max_{0\le u<4}s_{n+u}]
\end{equation}
are nested increasing intervals and eventually equal a fixed interval. A carry belongs to $A$ exactly when the five terms in \eqref{eq:s} have range at most one.
\end{lemma}
\begin{proof}
The shifted coordinates in \eqref{eq:carry} allow \eqref{eq:s} by choosing one initial integer arbitrarily. Substitution into the height gives
\begin{equation}\label{eq:convexheight}
\ell q_n=(1-t_1)s_{n+1}+(t_1-t_2)s_{n+2}+(t_2-z)s_{n+3}+zs_{n+4}-s_n.
\end{equation}
The four coefficients are positive and sum to one. If $s_n$ lay outside the interval of the next four terms, integrality would force the absolute value in \eqref{eq:convexheight} to be at least one. Hence $I_n\subseteq I_{n+1}$. Bounded successive differences bound the length of every interval. Nested integer intervals of bounded length are eventually constant. In particular at sufficiently late times every four consecutive entries contain both extreme values. The five-term range equals the range of the last four terms by the same argument. Range at most one is equivalent to successive differences in $\{0,\pm1\}$ whose nonzero signs alternate. The excluded $\pm e_1$ cannot satisfy $|\ell q_n|<1$.
\end{proof}

Using $j=a-b$, $h=b-c$, and $k=c-1$, write $i=n+1$ and $\delta_n=d_n-e_n$. The carry formula is equivalent to
\begin{equation}\label{eq:potentialdiff}
\delta_n=(s_{i-1}-s_i)+j(s_{i+1}-s_i)+h(s_{i+2}-s_i)
+k(s_{i+3}-s_i)+(s_{i+4}-s_i).
\end{equation}
The coefficients are nonnegative and sum to $a+1$, and every actual digit difference obeys $|\delta_n|\le a$.
\begin{lemma}[Extremal compression]\label{lem:compression}
If an equal-point pair ever has an unsafe carry, it gives an infinite sequence with values $0,1,2$, each four consecutive values containing 0 and 2, whose differences satisfy the bound $|\delta_n'|\le a$ in \eqref{eq:potentialdiff}.
\end{lemma}
\begin{proof}
Work in the stable tail of Lemma~\ref{lem:potential}. Its range has width at least two by parent closure. Replace its minimum by zero, maximum by two, and all strict intermediate integers by one. Each four-term window still contains both extreme values. At an extreme centre every original difference in \eqref{eq:potentialdiff} has the same sign and shrinks in modulus. At an intermediate centre the new differences are in $\{-1,0,1\}$; their weighted sum could have modulus greater than $a$ only if every positive-weight term had the same sign and modulus one, because the integral weights sum to $a+1$. This would give original differences of the same sign each of modulus at least one, contradicting $|\delta_n|\le a$. This argument uses only the necessary bounds and does not assert that the compressed sequence is itself an actual address pair.
\end{proof}

\begin{lemma}[Finite exclusion certificate]\label{lem:cycles}
For parameters in $P$, no infinite sequence as in Lemma~\ref{lem:compression} exists.
\end{lemma}
\begin{proof}
Use the graph of five-term ternary windows whose initial and terminal four terms each contain 0 and 2. This gives 122 possible vertices (by direct enumeration of words in $\{0,1,2\}^5$). Edges overlap four entries, and the six-term combined word is admitted when the two integral-affine inequalities $a+\delta'\ge0$ and $a-\delta'\ge0$ hold. An infinite path for a fixed parameter contains a simple directed cycle for that same parameter. The parameter region $P$ is partitioned by the following four substitutions, with independent $x,y,z\ge0$ integral:
\begin{equation}\label{eq:cones}
\begin{array}{c|c}
\text{case}&(c,h,j)\\\hline
h=c-2&(3+x,1+x,y)\\
h=c-1&(2+x,1+x,y)\\
h\ge c&(1+x,1+x+y,1+y+z)\\
1\le h\le c-3&(4+x+y,1+x,2+x+y+z)
\end{array}
\end{equation}
These are disjoint and exhaustive, since $h\ge1$, $h<c+j$ and $\max(h,j)\ge c-2$. In each case take the union of all edges realizable for some \emph{real} nonnegative variables, allowing different parameters on different edges. The following certificate counts are obtained by exact linear inequalities and complete cycle enumeration:
\begin{equation}\label{eq:cycletable}
\begin{array}{c|r|r|r|r}
\text{case}&\text{edges}&\text{live V/E}&\text{cycles}&\text{feasible}\\\hline
1&226&80/124&58&0\\
2&220&34/42&6&0\\
3&214&0/0&0&0\\
4&196&42/50&3&0
\end{array}
\end{equation}
Here feasibility of a system can be checked by eliminating a variable: rows with positive coefficient $P$ and negative coefficient $N$ are paired using multipliers $-N$ and $P$, with zero-coefficient rows kept. The existence of a real value between all lower and upper bounds is exactly the resulting system, so repeating this operation is exact. In the graph retaining only vertices from which an infinite path is possible, every simple cycle is enumerated by starting at its least indexed vertex and visiting distinct vertices. The certificate consists of the full list of the 67 simple cycles and, for each, a nonnegative integral linear combination of two or three original inequalities and the bounds $x,y,z\ge0$ which equals a negative constant. For instance, in the first cone the cyclic word $0022$ gives $2x+(a+\delta'_1)+(a-\delta'_0)=-2$, an impossibility. The finite data in Certificate~I supply these combinations and can be checked by comparing coefficients and the negative constants. A second exact check of candidate edges by independent active triples of constraints is valid because every nonempty intersection with the nonnegative orthant has a vertex (minimize the sum of coordinates on a nonempty bounded sublevel). Thus \eqref{eq:cycletable} excludes all cycles with a common real parameter. Any fixed integer parameter infinite path is impossible.
\end{proof}
\begin{corollary}[Safe contact on the entire positive region]\label{cor:safe}
If the parameters lie in $P$ and two tiles in the inverse-greedy tiling meet, their label difference belongs to $A$.
\end{corollary}
\begin{proof}
For two cylinders of $K$, an equal-point pair with unsafe difference would contradict Lemmas~\ref{lem:compression} and \ref{lem:cycles}. Any finite set of environmental labels eventually has the common parent zero by the finiteness property. Scaling an intersection by the corresponding power of $H$ turns it into a genuine cylinder intersection of $K$ with the same fine labels, by \eqref{eq:cylinder}. This proves the claim for the environmental tiling as well.
\end{proof}

\section{The three negative domains}\label{sec:negative}
The escape of one pair from $A$ is insufficient to prove non-ball topology. A third source could bridge that pair. We first explain why isolating one actual numerical source in the \emph{complete} source graph yields a topological obstruction, and then exhibit such an isolation throughout $\mathcal D$.

\begin{lemma}[Isolation from permanent competitors]\label{lem:isolate}
Suppose a point has distinct numerical addresses and for a specified reference stream every comparison stream whose carries all remain in $A$ is the reference numerical stream itself. Then at some finite depth its complete source graph has an isolated vertex and at least one other vertex.
\end{lemma}
\begin{proof}
There are only finitely many other numerical streams by Lemma~\ref{lem:finite}. Each leaves $A$ at a finite depth and never returns. Take the maximum of those depths. The complete source graph there contains the isolated reference source and the source of any other stream.
\end{proof}

\begin{proposition}[Local nonmanifold obstruction]\label{prop:local}
If the complete source graph of $x\in K$ is disconnected at some depth, $x\in\partial K$, the boundary has no two-manifold chart at $x$, and $K$ has no three-manifold-with-boundary chart there.
\end{proposition}
\begin{proof}
Fix the depth, write $P_u=H^rT_u$, and let $\mathscr S$ be all its central labels containing $x$. Choose an open ball $N$ about $x$ avoiding every central cylinder of that depth not containing $x$. For every $y\in N\cap\operatorname{int}K$, every ambient tile incident at $y$ is central: an exterior tile containing an interior point of $K$ would have interior points arbitrarily close to that point, impossible for a one-fold tiling. Thus its incident labels are in $\mathscr S$ and their graph is connected by Lemma~\ref{lem:env}. Each such $y$ belongs to only one graph component. For every component $C$ put
\begin{equation}\label{eq:separation}
U_C=N\cap\operatorname{int}K\cap\bigcup_{u\in C}P_u .
\end{equation}
These are finitely many disjoint relative closed-and-open parts covering $N\cap\operatorname{int}K$. Each accumulates at $x$, by regular closedness of its incident tile. The same ambient incidence lemma rules out $x\in\operatorname{int}K$. If $S=\partial K$ had a two-manifold chart at $x$, the local Jordan--Brouwer separation theorem of Lemmens \cite[Theorem 2]{Lemmens} would imply that, for a sufficiently small ambient ball and then a suitably smaller concentric ball, exactly two components of the complement of $S$ in the larger ball meet the smaller. But distinct $U_C$ and the exterior of $K$ are disjoint relatively clopen sets in that complement, all accumulating at $x$. There are at least three, a contradiction. For a manifold-with-boundary chart at $x$, its manifold interior is the ambient interior by invariance of domain in dimension three, and the ambient boundary coincides locally with the manifold boundary. Thus such a chart would also induce a two-manifold chart on $S$. This proves both assertions without assuming local flatness of $S$.
\end{proof}

\subsection{Exact periodic witnesses}
We employ the periodic carries of \eqref{eq:potentialdiff}. A two-valued period-two integer potential with amplitude at least two requires $a\ge2(c+j)$, which is exactly $D_2$. For a period-three potential of width at least two, either its three values are distinct or one extreme is unique. In the distinct case each of the two weights $j+1,h+1$ multiplies the entire amplitude at one of the two extremes, while the other contribution has modulus at least one; in the two-valued case the isolated extreme has both weights multiplying the amplitude. Thus the necessary inequalities are $a\ge2(j+1)+(h+1)$ and $a\ge(j+1)+2(h+1)$, equivalent to $W$. The witnesses below are real digit streams, not merely potentials satisfying necessary inequalities.

\paragraph{The three-period family $W$.}
Set $m=c$ and put $\kappa=j$ if $h=0$, and zero otherwise. The reference and comparison streams are $UA^\infty$ and $VB^\infty$, with
\begin{equation}\label{eq:Wwords}
\begin{array}{ll}
U=(0,0,m,m-1),&A=(a,m-h-3-\kappa,b),\\
V=(1,m-2,h+1,m-h+j),&B=(m-j-3,a-\kappa,m+j).
\end{array}
\end{equation}
For the reference cycle the letter path is $2,1,3,2$. Its preceding prefix ends at letter 2; if $a=m$ the digit $m$ in the prefix is read using the preceding zero and the edge from 2 to 1, otherwise it is a loop at 1. For the comparison stream, when $h\ge1$ the first four digits can all be read at 1, and the cycle has letter path $1,2,1,1$. When $h=0$ the third prefix digit enters letter 2 and the fourth returns to 1; the cycle is $1,3,2,1$. All digits satisfy \eqref{eq:edges} by $0\le h,j\le m-3$. After the prefixes the successive carries have entered the cycle
\begin{equation}\label{eq:Wcycle}
(-1,2,-1,-1)\longrightarrow(2,-1,-1,2)
\longrightarrow(-1,-1,2,-1)\longrightarrow(-1,2,-1,-1).
\end{equation}
This is verified by substituting \eqref{eq:Wwords} in \eqref{eq:carry}; the preceding four carries are $(0,0,0,-1)$, $(0,0,-1,2)$, $(0,-1,2,-1)$, $(-1,2,-1,-1)$. Boundedness proves equality of values. The numerical streams differ.

\paragraph{The two-period family $D_2$.}
Put $D=2(c+j)$ and $z_0=b-2c-j\ge0$, so $a=D+z_0$. The tails are $(D,0)^\infty$ and $(0,D)^\infty$. Use the following pairs of prefixes, in the indicated disjoint cases.
\begin{equation}\label{eq:D2words}
\begin{array}{c|l|l}
\text{case}&U&V\\\hline
c\ge2&(1,a,b-2c+2,0,0)&(0,a-c+2,0,b-j-2c+2,D-1)\\
c=1,\ j\ge1&(b+1,a-1,b,0,0)&(b,a,0,b-j,2j+1)\\
c=1,\ j=0,\ m=a=b&(2,m-1,m,0,0,m,0,0,0)&(1,m-1,0,0,1,m,1,m-1,1)
\end{array}
\end{equation}
In the first case the reference first digit enters letter 2 and the second returns to 1. If $c=2$, the comparison first two digits use the same route; for $c>2$ the second comparison digit is a loop at 1. In the second case the first two comparison digits use the path $3,2,1$; the first reference digit $b+1$ can start at 2 when equal to $a$. For the third row each large digit $m$ can be read from 2, entered on the preceding smaller digit, or directly by starting at 2 when the first digit equals $m$. All remaining prefix digits are smaller than $a$ and the alternating tail is legal, even when $D=a$ (maximal digits are read from 2 after a zero entering 2). Formula \eqref{eq:carry} gives the state $(-2,2,-2,2)$ after each pair of prefixes, then alternates with its negative. This proves the equal-point assertions.

\paragraph{The four-period family $D_4$.}
For $b=c$ and $j=a-c\ge1$, let $x=(j-c)_+$ and $y=(c-j)_+$. The words are
\begin{equation}\label{eq:D4words}
\begin{array}{ll}
U=(c,1,a,(c-j-1)_+),&A=(a,x,0,y),\\
V=(c+1,c,a-1,(j-c+1)_+),&B=(0,y,a,x).
\end{array}
\end{equation}
For $c\ge2$, the first reference digit is a loop at 1 and the next enters 2. For $c=1$, the first three digits use the path $4,3,2,1$; hence allowing the initial fourth letter is essential. The fourth digit is smaller than $c$ and can enter 2. The inequalities $x<a$, $y<c$ make the tails legal. The comparison first digit, if equal to $a$, starts at 2; its remaining prefix digits can be read at 1. The prefix carry is $(-1,1,1,-1)$, followed by its cyclic shifts under the digit differences $a,j-c,-a,c-j$. It is bounded, and every period has adjacent equal nonzero signs. Thus the two streams are actual equal-point streams.

\subsection{All safe competing streams are excluded}\label{sec:competitors}
For each reference prefix and period above, use phases $p$ which advance through the prefix and thereafter cycle through the period. A state is $(p,i,q)$, where $i$ is the comparison letter and $q\in A$ is the carry. Every initial letter at zero carry is used. For a candidate new last coordinate $s\in\{-1,0,1\}$ with $q'=(q_2,q_3,q_4,s)\in A$, the comparison digit is uniquely determined:
\begin{equation}\label{eq:competitor}
e=d_p+q_1-aq_2-bq_3-cq_4-s .
\end{equation}
A transition is admitted only when the digit bounds from \eqref{eq:edges} and the defining inequalities of the parameter branch are feasible. Taking the union over all real parameters in the branch overestimates the actual safe graph. Every required comparison is thereby retained, since the digit boundaries are affine on each chosen branch. From all roots take all reachable states and repeatedly remove states with no remaining successor. The result is exactly the set of states admitting an infinite continuation. The finite graph certificate is as follows. In the $W$ cases $m=c\ge3$, $0\le h,j\le m-3$; the two $D_4$ cases split at $j=c$.
\begin{equation}\label{eq:safegraphs}
\begin{array}{l|r|r|r}
\text{branch}&\text{reachable V/E}&\text{live V/E}&\text{live}\ q\ne0\\\hline
W,\ h=0&156/195&8/9&0\\
W,\ h\ge1&158/197&7/7&0\\
D_2,\ c\ge2&104/138&8/10&0\\
D_2,\ c=1,j\ge1&100/131&9/11&0\\
D_2,\ c=1,j=0&221/267&13/15&0\\
D_4,\ 1\le j<c&139/172&8/8&0\\
D_4,\ j\ge c&179/227&10/10&0
\end{array}
\end{equation}
Certificate II records the full forward graph, its live states and a strictly decreasing rank for every possible nonzero safe continuation that cannot live forever. For each digit edge, feasibility is checked by the exact elimination described in Lemma~\ref{lem:cycles}, and independently by integer determinant checks of vertices of the constrained polyhedron. The finite recurrence for deletion is $S_{r+1}=\{q\in S_r:\text{a successor belongs to }S_r\}$, beginning with all reachable states. Its fixed point comprises precisely the live states (finite branching). Thus the last column is not a count of sampled addresses. Because every immortal state has $q=0$, \eqref{eq:competitor} forces its digit to equal the reference digit. Moreover any infinite path from a root must be wholly in this live set: every vertex on it has an infinite future. Hence the only permanently safe numerical comparison is the reference stream. Lemma~\ref{lem:isolate} and Proposition~\ref{prop:local} give the negative assertions of Theorem~\ref{thm:main} on all of $\mathcal D$.
\begin{remark}
Uniform depth bounds are also available. If a periodic reference word has the same set of possible terminal letters at two depths separated by a whole tail period, any distinct equal-value stream sharing the earlier numerical head could be delayed by arbitrary multiples of that period. The resulting infinitely many distinct equal-point streams would contradict Lemma~\ref{lem:finite}. The reference terminal sets agree at depths 6 and 9 in $W$, at the end of each $D_2$ prefix and the following period, and at depths 5 and 9 in $D_4$. Retaining only nonzero safe states from those cutoffs gives an empty frontier by depth 12 for $W$, by depths 9, 9 and 13 in the three $D_2$ cases, and by depths 7 and 8 in the two $D_4$ cases. These bounds are additional finite consequences; the preceding proof needs only existence of a finite isolated-source depth.
\end{remark}

\subsection{Unsafe comparisons versus disconnected complete fibres}\label{sec:bridges}

\begin{theorem}[Complete source classification]\label{thm:sourceclass}
There exists an equal-point pair of genuine numerical addresses whose carry leaves the safe set $A$ if and only if the parameter belongs to $W\cup D_2\cup\{b=c\}$. There exists a point with disconnected complete source graph at some level if and only if the parameter belongs to $\mathcal D$. For either small diagonal anchor every complete source graph has diameter at most two; on $P$ it is a clique of at most four vertices.
\end{theorem}
\begin{proof}
On the entire positive region all comparisons are safe by Corollary~\ref{cor:safe}; its full clique bound follows from the complete nerve proved in the next section. In $\mathcal D$ the preceding explicit isolated-source witnesses establish both existence assertions. To exhibit unsafe comparisons for every diagonal parameter $m=a=b=c$, take the two numerical streams and the bridging stream
\begin{equation}\label{eq:diagbridgewords}
 \begin{gathered}
 (0,0,1,m-1)(m,0,0,m)^\infty,\\
 (1,m-1,0,0)(0,m,m,0)^\infty,\\
 (0,0,0,0)(m,0)^\infty .
 \end{gathered}
\end{equation}
The first pair enters the unsafe four-cycle by \eqref{eq:carry}; each comparison from an end to the third remains in $A$. All three are legal, by the reverse edge table \eqref{eq:edges}. Their respective periodic walks are $2,1,1,3,2$; $1,3,2,1,1$; and $2,1,2$. When $m=1$ the first two prefix walks are $1,1,2,1,2$ and $2,1,1,1,1$; when $m\ge2$ they are $1,1,1,1,2$ and constant 1. The bridging prefix walk is $1,1,1,1,2$. Thus bounded carries give a genuine unsafe pair on all diagonals, but the bridge shows why this pair itself cannot certify a disconnected fibre.

To establish the universal bridge for the two small diagonal cases, first bound \emph{all} their equal-point comparisons. For $m=1,2$ the 122-window graph of Lemma~\ref{lem:cycles} has six vertices with infinite continuation. Four form the rotations of the repeated sequence $0,1,2,1$; the other two are $00121$ and $22101$, each entering a rotation in one step. If there is an unsafe carry, subtract the stabilized minimum from the original integer potential. Its late extrema have width $R\ge2$, and the compressed pattern forces $s_{4l}=0$, $s_{4l+2}=R$, with the intervening terms strictly between them, after a phase translation. At a minimum, \eqref{eq:potentialdiff} reduces to $s_{i-1}+(m-1)s_{i+3}\le m$. The two positive intervening integers force $s_{4l-1}=1$. At a maximum its symmetric form gives $s_{4l+1}=R-1$. Thus the late repeated pattern is $0,R-1,R,1$; at its second term \eqref{eq:potentialdiff} gives $m(R-1)\le m$. Hence $R=2$. Nestedness proves that every five-term window of every actual comparison has width at most two, including all earlier times.

Build the complete width-two comparison graph from the sixteen zero-carry ordered initial letter pairs, following both actual letter edges. Peel states without infinite continuation, and augment each live pair history by a subset of pairs $(r,k)$ of possible bridge carry and bridge letter. Initially the subset is all four $(0,k)$. If the pair reads $d,e$ and has new carry $q'$, try each actual bridge edge reading $f$ from $k$, update $r$ by \eqref{eq:carry} with $d-f$, and retain precisely $r'\in A$ and $r'-q'\in A$. Exhaustive finite reachability gives
\begin{equation}\label{eq:diagbridgetable}
 \begin{array}{c|r|r|r|r}
 m&pair states&live&augmented&empty subsets\\\hline
 1&1672&112&5739&0\\
 2&1600&106&7281&0
 \end{array}
\end{equation}
Hence for every fixed infinite actual address pair and every length there is a bridge prefix satisfying both comparison conditions. The finitely branching tree of such prefixes has an infinite branch. This single actual address is safe relative to both ends, and has equal value by boundedness. At a given depth any pair of actual sources can be extended to infinite addresses, so their complete source graph has distance at most two between them. Thus neither exceptional positive diagonal parameter has a disconnected source graph. All claimed equivalences follow.
\end{proof}

\section{The complete Kuhn nerve and the boundary sphere}\label{sec:boundary}
Throughout this section the parameter lies in $P$. Corollary~\ref{cor:safe} identifies the permissible differences for all environmental contacts. We first identify the entire nerve, and then the topology of its intersections, without assuming a solid ball.

\subsection{The complete nerve}
For $w\in\mathbb Z^4$, let $s_i(w)=w_1+\cdots+w_i$ and $X_i(w)=s_i(w)-s_4(w)$ for $1\le i\le3$. Every class modulo $\mathbb Z e_1$ has a unique height representative, so $X$ identifies $\Gamma$ with $\mathbb Z^3$. In the cumulative coordinates an alternating difference is a 0--1 vector or its negative, without the two excluded nonzero constant vectors. Its permissible quotient differences are exactly
\begin{equation}\label{eq:neighbors}
\mathcal N=(\{0,1\}^3\setminus\{0\})\cup -(\{0,1\}^3\setminus\{0\}).
\end{equation}
Conversely every such difference gives its height representative in $A$, because the four cumulative weights
\begin{equation}\label{eq:omega}
\omega=(1-t_1,t_1-t_2,t_2-z,z)
\end{equation}
are positive with sum one. A nontrivial subset weight lies in $(0,1)$, and changing its indicator to the negative indicator of its complement gives the alternative representative. The edges \eqref{eq:neighbors} are the edges of the standard Kuhn tetrahedralization $\Delta$: its simplices are the chains in lattice unit cubes ordered componentwise. Every clique consists of comparable vertices in one unit cube, hence is a simplex. The true tiling nerve is accordingly a subcomplex of $\Delta$.
\begin{lemma}\label{lem:nerve}
Every simplex of $\Delta$ occurs in the true nerve.
\end{lemma}
\begin{proof}
Suppose a tetrahedron $\sigma$ is missing. Let $\mathscr B$ consist of every nonadjacent pair and the four vertices of $\sigma$, whose true tile intersections are empty. With $d_w(y)=\operatorname{dist}(y,T_w)$ put
\begin{equation}\label{eq:displacement}
\eta(y)=\min\left(1,\inf_{J\in\mathscr B}\max_{w\in J}d_w(y)\right).
\end{equation}
It is 1-Lipschitz and positive: all families of maximum distance below one come from the finitely many nearby tiles, and each such forbidden family's maximum is positive. Normalize the weights $(\eta(y)/2-d_w(y))_+$, of positive sum, and use them as barycentric weights of the quotient-lattice embedding $v_w=w-\ell(w)e_1\in E^s$. Local finiteness gives a continuous map $f:E^s\to E^s$. Its support is a clique and never all vertices of $\sigma$, so its image avoids that tetrahedral interior. Yet $\pi w-v_w=\ell(w)\pi e_1$ is bounded, and \eqref{eq:tileSeries} yields a uniform bound on $\|f(y)-y\|$. For any $x$, the map $y\mapsto x+y-f(y)$ sends a sufficiently large closed ball around $x$ into itself. Brouwer's theorem gives a fixed point, thus $f(y)=x$. This contradicts omission of an interior point of $\sigma$. Every tetrahedron occurs and so do its faces.
\end{proof}

\subsection{Interval fibres and higher intersections}
Let $G:|\Delta|\to|\Delta|$ be the affine simplicial extension of $g$, which is simplicial by Lemma~\ref{lem:parentclosure}. The relations $w_2=X_2-X_1$, $w_3=X_3-X_2$, $w_4=-X_3$ give $w_1=-\lfloor\lambda(X)\rfloor$, where
\begin{equation}\label{eq:lambda}
\lambda(X)=-t_1X_1+(t_1-t_2)X_2+(t_2-z)X_3 .
\end{equation}
Direct substitution into \eqref{eq:parent} yields, at lattice vertices,
\begin{equation}\label{eq:G}
G(X)=(X_1-X_3+\lfloor\lambda(X)\rfloor,X_1-X_3,X_2-X_3).
\end{equation}
\begin{lemma}\label{lem:fiber}
Every fibre of $G$ is a nonempty compact interval, possibly a singleton, on a line parallel to $(1,1,1)$.
\end{lemma}
\begin{proof}
The last two affine coordinates in \eqref{eq:G} are globally linear; fixing them determines the line. Each Kuhn tetrahedron contains the main-diagonal endpoints $X,X+(1,1,1)$ of its unit cube. Their $\lambda$ difference is $-z\in(-1,0)$, so the directional slope of the first coordinate is 0 or $-1$ in that simplex. This coordinate is continuous and nonincreasing along the entire line. It differs by at most one from the globally linear function $X_1-X_3+\lambda(X)$ (interpolate the vertex bounds). The latter has slope $-z$, so the two ends tend to opposite infinities. Hence all fibres along this line are nonempty compact intervals.
\end{proof}

Write $S_\sigma=\bigcap_{w\in\sigma}T_w$ for each simplex. The parent relation gives the equality
\begin{equation}\label{eq:refinement}
 S_\sigma=\bigcup_{\dim\tau=\dim\sigma,\ G(\tau)=\sigma}H S_\tau .
\end{equation}
Indeed for a point in the coarse intersection, select one fine tile containing it from every distinct coarse colour. The complete true nerve makes their labels a simplex with distinct parent labels, giving the reverse inclusion. The forward inclusion is \eqref{eq:tiles}.
\begin{proposition}\label{prop:higher}
Tetrahedral intersections are singletons. Triangular intersections are arcs, with endpoints the two distinct tetrahedral intersections of the incident tetrahedra.
\end{proposition}
\begin{proof}
For a coarse tetrahedron the barycentre preimage lies at isolated points in fine tetrahedra mapping nondegenerately onto it. By Lemma~\ref{lem:fiber} it is a singleton. Iterating the single-term identity \eqref{eq:refinement} bounds the diameter by $C\|H^n\|\to0$, and Lemma~\ref{lem:nerve} gives nonemptiness.

For a coarse triangle, the barycentre fibre has the barycentres of all nondegenerate preimage triangles as vertices and intervals across fine tetrahedra mapping onto the triangle with exactly one repeated vertex. The endpoints meet the unique nondegenerate preimages of its two incident tetrahedra; when the fibre degenerates, the two tetrahedra share the one preimage triangle. In the nondegenerate case each end face has a degenerate tetrahedron on one side and a nondegenerate one on the other, so the endpoints cannot meet the same nondegenerate tetrahedron. Equation \eqref{eq:refinement} expresses the true triple intersection as the ordered chain of these fine triple intersections. Consecutive pieces meet at the single point of the connecting fine tetrahedron, and nonconsecutive pieces are disjoint (any extra meeting would give another connecting tetrahedron in the true nerve). The two coarse end points are distinct since equality would produce a fivefold intersection. Each lies only in the prescribed end piece, since the nondegenerate fine tetrahedron has exactly one face mapping onto the coarse triangle.

Repeat the chain refinement, using a model unit interval subdivided equally at every level and matching specified endpoints. Actual meshes tend to zero by contraction. Model meshes also tend to zero: otherwise a finitely branching infinite nested chain of intervals bounded away from zero would eventually never split. Its corresponding true pieces would then remain equal while their diameters tend to zero, contradicting their distinct labelled endpoints. Thus model and true nested chains determine unique points; the intersection and endpoint identities imply inverse continuous maps by the finite closed covers and vanishing meshes.
\end{proof}

\subsection{The boundary disk systems}
For $\tau\in\Delta$, let $D_\tau$ be its closed barycentric dual cell. It is a PL ball of dimension $3-\dim\tau$ and
\begin{equation}\label{eq:dual}
 D_\tau\cap D_\rho=D_{\tau\cup\rho}
\end{equation}
with empty intersection when the union is not a simplex. For an edge $e$ the prescribed real boundary curve is
\begin{equation}\label{eq:curve}
 \Gamma_e=\bigcup_{\rho\supset e,\,\dim\rho=2}S_\rho .
\end{equation}
By Proposition~\ref{prop:higher} and the complete nerve, these true arcs have precisely the incidences of the polygonal boundary of $D_e$. Consequently $\Gamma_e$ is a Jordan curve with a labelled boundary homeomorphism.
\begin{lemma}\label{lem:diskmodel}
Fine edges mapping onto $e$ form an ordered chain. Their dual disks glue along consecutive complete boundary arcs into a PL disk, with entire boundary corresponding to $\Gamma_e$. The corresponding true patches have exactly the same incidences with these arcs and that boundary.
\end{lemma}
\begin{proof}
The preimage interval of the edge barycentre has fine edge barycentres as vertices and intervals across triangles mapped onto the edge. No fine tetrahedron maps entirely to an edge, since the last two coordinates of \eqref{eq:G} have rank two on each full-dimensional simplex. Distinct fine edges in a common simplex mapping to $e$ must share a vertex, or that simplex would be a forbidden tetrahedron mapping to an edge. Their fine triangle then maps onto $e$, so the two barycentres are consecutive. Conversely every consecutive pair has this form. For the true pair intersections, \eqref{eq:refinement} gives the same decomposition, and Proposition~\ref{prop:higher} identifies consecutive common arcs and excludes nonconsecutive intersections. Glue the dual disks in order: consecutive disks meet along a full boundary arc, and the two seams of an intermediate disk are disjoint because nonconsecutive disks are disjoint. The resulting model is a PL disk.

The remaining boundary arcs correspond to fine triangles mapping onto coarse triangles containing $e$. Every such coarse triangle's true arc is fully covered by the fine triangle chain of Proposition~\ref{prop:higher}, and each fine triangle has exactly one edge mapping onto $e$. Thus the arcs exhaust $\Gamma_e$. Conversely, if a point in the fine pair intersection belongs to $\Gamma_e$, some additional coarse colour occurs in its true incident fine simplex. Choosing a fine label of that colour supplies a fine triangle containing the pair and mapping onto a coarse triangle. There is no extra contact with the coarse boundary away from the indicated fine arcs. Thus all boundary identifications, not just those along consecutive seams, are exact.
\end{proof}

\begin{theorem}\label{thm:sphere}
Every tile in $P$ has two-sphere boundary, and every edge intersection is a closed disk.
\end{theorem}
\begin{proof}
For a tile $T_w$, its regular closedness and local finiteness identify its boundary with the union of fourteen pair intersections. Use the sphere $\partial D_w$ as model. The arc and point theorems first identify its one-skeleton. At each refinement Lemma~\ref{lem:diskmodel} supplies a disk model with its whole boundary matching the prescribed curve. A chosen boundary parameterization extends radially over the model disk. On shared parent edges use the common true subarc partition and the existing parameterization. The complete boundary identities ensure both incident faces agree. Inductively this gives nested finite model disk partitions $D_{n,i}$, increasing one-skeleta $J_n$, true patches $F_{n,i}$, and consistent labelled skeleton homeomorphisms. Actual meshes tend to zero, bounded by $C\|H^n\|$, while we do not claim that model meshes tend to zero.

The nested compact relation
\begin{equation}\label{eq:Q}
 \bigcap_n\bigcup_i(D_{n,i}\times F_{n,i})
\end{equation}
defines a continuous surjection $Q:S^2\to\partial T_w$. Compactness and nesting give both projections onto. For a fixed model point, the corresponding true patches meet according to the labelled incidences and their diameters tend to zero; hence its target is unique. Closedness of the graph gives continuity. Restricting the construction to one parent patch gives $Q(D_{n,i})=F_{n,i}$, and on $J_n$ the map equals the specified skeleton homeomorphism. A fibre $C$ is a decreasing intersection of finite unions of model disks whose true labels contain its image point. At each level these disks pairwise meet, so $C$ is a continuum. It meets each $J_n$ at most once.

The one-skeleton of a finite regular disk decomposition of a sphere remains connected after deleting any one point: each disk boundary minus that point is connected; if the punctured skeleton were disconnected, assigning the remaining disk interiors to their respective boundary components would separate the punctured sphere. Consequently all $J_n\setminus C$, being connected and nested, lie in one component of $S^2\setminus C$. If another component $V$ existed, it would be open and avoid all the skeleta. At every level it would belong to a single model disk interior, so $Q$ would be constant on $V$ by the shrinking actual mesh. Its nonempty boundary belongs to $C$, and continuity forces this constant to be the image of $C$, a contradiction. Thus $C$ is nonseparating. The fibre decomposition is upper semicontinuous (the map is continuous on a compact space), and no fibre is the entire sphere (the root skeleton is mapped injectively). Moore's sphere decomposition theorem \cite{Moore} identifies the quotient, which is $\partial T_w$, with $S^2$.

A true root face $F_e$ is a closed proper subset of this sphere, because its disjoint model opposite has a disjoint true face by the nerve. It cannot equal the prescribed Jordan curve alone: composing $Q|_{D_e}$ with the inverse boundary map would give a retraction of a disk onto its boundary. Off the curve it meets no other root face, so $F_e\setminus\Gamma_e$ is open in the sphere. Jordan--Schönflies divides the sphere along $\Gamma_e$ into two open disks. Since $F_e$ is closed and its intersection with each open disk is open, it contains all or none of each. Being proper and larger than the curve, it is one closed disk. This identifies every pair intersection and all lower incidences.
\end{proof}
Counting simplices incident at a vertex of the Kuhn triangulation gives fourteen dual faces, thirty-six dual edges and twenty-four dual vertices. This is a boundary theorem and by itself gives no assertion about the tameness of the solid.

\section{Compatible solid models and relative shrinking}\label{sec:shrink}

We now construct the three-dimensional model without identifying any actual solid with a ball in advance. The result of the preceding section supplies the precise label-preserving homeomorphisms on all true boundaries.

\begin{lemma}[One-step aggregate model]\label{lem:aggregate}
The closed dual cells with the same coarse parent label aggregate into a PL three-ball, and the full family of aggregates has the same face poset as the coarse dual tiling.
\end{lemma}
\begin{proof}
For any coarse simplex $\sigma$ put
\begin{equation}\label{eq:aggregate}
 A(\sigma)=\bigcup_{\dim\tau=\dim\sigma,\,G(\tau)=\sigma} D_\tau .
\end{equation}
Then $A(\sigma)=\bigcap_{w\in\sigma}A(w)$: a common point of the coarse-colour aggregates determines a fine simplex of incident dual cells, from which one selects a label of every requested colour. Conversely each fine simplex in the displayed union determines that common intersection. For a vertex, edge, triangle or tetrahedron, the interval-fibre theorem for its barycentre yields a single chain of fine simplices of equal dimension. Each consecutive pair shares a fine coface with one repeated coarse label, hence their dual balls meet in a full codimension-one dual ball. Nonconsecutive blocks have empty intersection: a common coface would give an additional connecting simplex in the interval fibre. The incoming and outgoing seams in an intermediate ball are disjoint, since nonconsecutive blocks cannot meet. Thus repeated gluing along entire boundary disks (or endpoints in dimension one) produces a PL ball. Precisely the exposed boundary blocks are the aggregates of the proper coarse cofaces, so
\begin{equation}\label{eq:aggregateboundary}
\partial A(\sigma)=\bigcup_{\eta\supsetneq\sigma}A(\eta).
\end{equation}
Equations \eqref{eq:aggregate}--\eqref{eq:aggregateboundary} preserve the full face poset. Match its vertices, then edges, faces and three-cells by dimensional induction using radial extension of homeomorphisms on model ball boundaries. Local finiteness gives a tiling homeomorphism. Pulling the fine model back into the coarse cells, and repeating, gives compatible regular subdivisions of the abstract model at every natural depth. This does not yet impose a small model mesh.
\end{proof}
At any stage, the boundary chart on a model parent ball can be chosen to be the already prescribed map to its actual sphere. Indeed the complete face identifications of Theorem~\ref{thm:sphere} give a homeomorphism of the new whole two-dimensional skeleton by first matching points, then arcs, then disks. Its restriction to the model parent boundary differs from the prescribed one by a sphere self-homeomorphism. Extend that self-homeomorphism radially in the \emph{model} parent ball and pull back the newly placed children; no radial extension over an actual unknown solid is attempted. On a common parent face, both adjacent subdivisions are thus pulled back by the same already specified chart. They coincide pointwise. Repeating at every level gives consistent homeomorphisms of the whole old and new model skeleta to the actual skeleta, preserving every finite face inclusion. The model fine balls remain tame: at each finite stage the local placement is the image of the PL subdivision under a ball self-homeomorphism, extended to the ambient space along its sphere. For any fixed finite natural level the entire pattern is ambiently homeomorphic to the original PL pattern by compatible dimension-by-dimension extensions. This also proves that a finite union of same-level model balls verified to be a PL ball in the dual subdivision is tame in the adapted model.

\subsection{Stopping blocks and the five hypotheses of Bing's theorem}
Fix a natural ancestor tile $B$ and its model ball. A natural descendant with label $u$ at depth $r$ has an ancestor-contact mask
\begin{equation}\label{eq:mask}
 J_r(u)=\{d\in\mathcal N:g^r(u+d)=g^r(u)\}.
\end{equation}
In this expression and the remainder of this section the labels are written in quotient coordinates, with $g$ identified with the integer-vertex restriction of $G$. Its contact with the ancestor boundary is exactly the union of the faces whose directions do not belong to $J_r(u)$. This includes all edge and point contacts: an outside ancestor colour incident at such a point forms a nerve edge with every incident inside colour, so the point already belongs to the corresponding full closed face. More generally for a group $S$ of same-level labels, its model outer boundary faces are the directed crossing lattice edges $(u,v)$ with $u\in S$, $v\notin S$, $v-u\in\mathcal N$. Their face intersections are determined by the corresponding triangles and tetrahedra. Colour such a face external if the outside label is outside the specified ancestor, internal otherwise. At a boundary point of a group, precisely the existence of an incident external ancestor label identifies the intersection with the ancestor boundary. These colours therefore give the exact contact set, not an approximation.

On a simple dual-cell sphere, where three faces meet at each vertex, a nonempty proper union of closed faces whose face-adjacency graph and complementary face-adjacency graph are both connected is a closed disk. Indeed both colours are subsurfaces with boundary (no alternating four sectors are possible at a vertex), and their boundaries are finitely many disjoint Jordan curves; connectedness of the complement implies that a connected subsurface has only one boundary component, so it is a disk. For a group whose model is already a ball, the weaker condition of connectedness and nonseparation of the closed external contact suffices. It follows if the external face graph is connected and its complementary open set is connected: along an edge shared by two internal faces the complement of the closed external faces contains a path crossing the edge's interior point. Every point in the complement lies in or next to an internal face, and hence joins this connected union of face interiors and shared edges. Thus adjacency connectivity for the two colours is a sufficient test; empty external contact is allowed. The external colour must not equal the entire sphere. A group is called \emph{good relative to $B$} when its model is a tame ball and its boundary contact with $\partial B$ is empty or connected and nonseparating on its own sphere.

\begin{theorem}[Relative stopping criterion]\label{thm:stop}
Suppose that, for every natural ancestor tile $B$, every positive natural depth in it, and every natural tile $V$ of that depth inside $B$, there is a finite partition of $V$ into good stopping blocks relative to $B$. Each block may be a single deeper natural tile or a finite union of natural tiles at one deeper level, and is contained in $V$. Then each true tile is a closed three-ball, and the ambient homeomorphism of Theorem~\ref{thm:geometry} exists.
\end{theorem}
\begin{proof}
We use Bing's partition shrinking theorem \cite[Theorem 5]{Bing}, in the precise modern statement \cite[Proposition 4.6]{ThuswaldnerZhang}. For a tame model sphere $C=\partial B$, it applies to a refining sequence of partitions of $\mathbb R^3$ when every atom has tame spherical boundary; every atom meeting $C$ has connected nonseparating boundary contact with $C$; the exterior of $C$ is an atom in every partition; and for every fixed earlier partition and any $\varepsilon>0$, sufficiently deep bounded closed atoms intersect the entire earlier skeleton in sets of diameter below $\varepsilon$. It provides an ambient homeomorphism fixing the exterior pointwise and making the bounded atoms of some deep partition uniformly as small as desired. In particular the model boundary is fixed, by continuity.

Inside a current model natural ancestor ball $B$, choose a positive natural depth $d_1$ and perform the stipulated finite stopping partition in every natural tile at that depth. Call the resulting model partition $\mathcal P_1$. Its leaves use finitely many natural depths; let $L_1$ be their maximum. Repeat starting at $d_2>L_1$, and so on. Because each earlier leaf is a union of same-level natural tiles and natural parent chains are unique, every later deep natural tile lies wholly in one earlier leaf. Thus $\mathcal P_{i+1}$ refines $\mathcal P_i$. All true stopping blocks are contained in natural tiles at depths $d_i\to\infty$, so their true mesh tends uniformly to zero. The interiors of the model stopping blocks, with the exterior of $B$, form partitions satisfying the first four conditions. We verify the fifth separately.

Fix $i$ and let $S_i$ be the whole model skeleton of $\mathcal P_i$. It is a closed subset of the natural level-$L_i$ model skeleton, since it comprises all exterior faces of the old stopping blocks. Let $h_i$ be the model-to-true skeleton chart restricted to $S_i$. For any later model closed stopping block $C'$ with corresponding actual block $T'$,
\begin{equation}\label{eq:oldwall}
 h_i(C'\cap S_i)=T'\cap h_i(S_i).
\end{equation}
To prove the identity, pass to a common natural level refining both stopping partitions. All intersections with the old skeleton occur on this finer two-dimensional skeleton: an interior point of a refined atom cannot lie on an earlier atom boundary, since the atom is contained in that earlier atom. The consistent chart of the common level maps every fine closed face to the actual face, and its restriction to $S_i$ equals $h_i$. This proves both inclusions of \eqref{eq:oldwall}, including partial old edges and vertices. By compactness the inverse chart on $h_i(S_i)$ is uniformly continuous. The actual blocks $T'$ have uniformly vanishing diameters; hence \eqref{eq:oldwall} gives uniformly vanishing diameters of the model intersections with the fixed entire old skeleton. This is precisely the fifth hypothesis of Bing's theorem, without assuming that the new model balls have small diameters in advance.

Apply the theorem in $B$ to make all cells of one chosen $\mathcal P_i$ smaller than any specified bound. Then choose a common natural level strictly deeper than every stopped leaf; every such model natural cell lies in a shrunken stopping cell and inherits the diameter bound. Retain this common natural partition, not the grouped stopping partition, as the next stage. This distinction is essential: the good-contact certificate concerns natural ancestors, not arbitrary grouped ancestors. At the next stage apply the auxiliary stopping-sequence argument separately in each current natural model ball, with its own boundary as the fixed sphere. Every shrinking map fixes its parent exterior and boundary. The finitely many maps in a root tile therefore glue and preserve the entire earlier skeleton pointwise, including the common faces. The common depth can be chosen sufficiently large for all current parents. Choose bounds $2^{-r}$ at stage $r$. The resulting compatible model partitions and actual partitions both have meshes tending to zero.

A nested chain of corresponding closed tiles now determines a unique point on each side. This correspondence is independent of chains: two chains representing one point have meeting closed tiles at every stage, hence their corresponding tiles meet by the whole-skeleton chart, and their limiting points have distance at most twice the current mesh. The same argument gives an inverse. Continuity follows from finite closed covers: near any point at a fixed depth, one can avoid all finitely many same-level closed tiles not containing that point, so every sufficiently close point has an image in a tile meeting the given point's tile. Letting the mesh tend to zero proves continuity. The root ball is therefore homeomorphic to the true tile. Root tiles may be treated independently with the same initial chart on each common face; the locally finite closed-cover gluing lemma, applied also to the inverses, yields an ambient homeomorphism between the full tilings.
\end{proof}

It remains to prove the precise universal hypothesis in Theorem~\ref{thm:stop}. The following section makes the finite verification explicit. Notice that an initial root having one successful partition is not the required hypothesis. The proof must deliver a successful refinement at every reachable natural descendant state, including states reached after earlier good stopping states.

\section{Uniform stopping certificates for the positive domain}\label{sec:certificates}
We use raw quotient coordinates $Y=(w_2,w_3,w_4)$ in this section; the change from Section~\ref{sec:boundary} is the unimodular map $X=(-Y_1-Y_2-Y_3,-Y_2-Y_3,-Y_3)$. Write $\mathcal N_Y$ for the inverse image of \eqref{eq:neighbors} under this change. The neighbour differences in the third coordinate have magnitude at most one. We use the exact parent rule and actual digital intervals below rather than freely allowing all numerical digits.

\subsection{A finite state space with all actual descendants}\label{sec:state}
Put $\tau=(t_1,t_2,z)$, so a lattice label at height $r=\ell w\in[0,1)$ with raw-coordinate displacement $d$ has parent difference
\begin{equation}\label{eq:rawparent}
 (-\lfloor r+\tau d\rfloor,d_1,d_2).
\end{equation}
The fourteen rounding thresholds in $[0,1)$ are precisely the nontrivial subset sums of the four weights \eqref{eq:omega}. Let $W=(j,h,k,1)$ and let $\mathsf L$ shift a four-element subset index one place to the right, dropping an entry past 4. Directly from \eqref{eq:parry},
\begin{equation}\label{eq:digitweights}
\beta\omega_i=W_i+\omega_{i+1},\qquad\omega_5=0.
\end{equation}
For $S\subseteq\{1,2,3,4\}$ put $R_S=\sum_{i\in S}\omega_i$ and $w_S=\sum_{i\in S}W_i$. These give the sixteen endpoints (including 0 and 1) with order equal to the lexicographic order of the integer words
\begin{equation}\label{eq:word}
\bigl(w_S,w_{\mathsf LS},w_{\mathsf L^2S},w_{\mathsf L^3S}\bigr).
\end{equation}
Indeed \eqref{eq:digitweights} gives $\beta R_S=w_S+R_{\mathsf LS}$ and $0\le R_{\mathsf LS}<1$; repeated comparison is exact. The last weight 1 makes the sixteen words distinct (use the last position revealing a differing subset bit). Denote their ranks by $\rho(S)$ and number the fifteen left-closed right-open height intervals in this order. If a parent height is in interval $I$ of rank $\nu$, its inverse digits are consecutive nonnegative integers. The first integer digit whose next height reaches the lower endpoint $R_S$ is exactly
\begin{equation}\label{eq:childcut}
L_S(I)=w_S+\mathbf 1_{\nu<\rho(\mathsf LS)} .
\end{equation}
This follows by comparing $(r+d)/\beta$ with $R_S$, keeping equality at the lower endpoint. Differences of consecutive $L_S$ give exactly the multiplicities of the successive child intervals. Taking the endpoint 1 gives the total number of legal digits, either $a$ or $a+1$. For two children in the same height interval with the same parent, their ancestor masks agree: \eqref{eq:rawparent} is constant on that interval for every direction. In fact, if the parent mask is $J$ and the child has height interval $I'$, its new mask consists of those directions whose parent difference given by \eqref{eq:rawparent} is zero or is in $J$. This constructs all natural descendants of every root height by an exact finite transition system, with state $(I,J)$ of a height interval and a fourteen-bit mask. The zero mask is a root initialization, never silently regarded as a good contact at a positive depth. In $P$, $a\ge3$, each positive-depth child has another sibling, hence a nonempty mask. The all-one mask means empty exterior contact and is good.

For fixed parameters, take the union of reachable states from all fifteen root heights by iterating the full natural transition relation. Start rank zero with individually good natural cells. At each rank allow a finite grouping of one or more entire natural descendant levels inside the current cell into good blocks; those not placed in such a block must be natural single cells already of smaller rank. All possible actual ordered child types at a state are required to be covered. The certificate ends with each reachable positive-depth state assigned a rank. Induction on this rank gives a finite good relative partition of every actual natural cell in that state. This proves the exact universal hypothesis of Theorem~\ref{thm:stop} if the rank assignment is exhaustive.

\subsection{Column extension and a finitely saturated parameter region}\label{sec:columns}
Let $E=(0,0,1)$ in the raw quotient coordinates. The children of a natural cell form a consecutive column in direction $E$, one cell for each legal digit in increasing order. The dual of a consecutive interval of these labels is a model ball by successive full-disk gluing: nonconsecutive cells cannot meet by the neighbour relation. Removing the two directions $\pm E$ from $\mathcal N_Y$, the remaining directions have six horizontal projections
\begin{equation}\label{eq:ports}
(1,0),(1,-1),(0,-1),(-1,0),(-1,1),(0,1)
\end{equation}
in cyclic order, each with two successive vertical coordinates $d_p^-,d_p^+=d_p^-+E$. Their two faces at one cell share an edge since the corresponding three labels form a Kuhn triangle; across neighbouring cells the upper and lower faces pointing to the same external label also share an edge.
\begin{lemma}[Extension of a repeated height band]\label{lem:extension}
If two consecutive natural children have the same height interval and mask $m$, any number of copies of one occurrence of this mask in a column grouping can be inserted without changing the numbers of connected components of the two coloured face graphs of that group.
\end{lemma}
\begin{proof}
For the repeated mask, $m(E)=m(-E)=1$ because adjacent children are brothers. The common outside label in the two adjacent cells forces $m(d^-_p)=m(d^+_p)$ for all $p$. At each occurrence contract the two same-colour faces of a given horizontal projection to one port. Between consecutive occurrences the two like ports are joined by a same-colour edge, which may also be contracted. The two axial caps remain only at the ends of the enlarged segment. In each copy the cyclic port adjacency is that of \eqref{eq:ports}. The only cross-layer face adjacencies use a common outside label, so the same-colour quotient graph is exactly the original graph, including adjacency to the preceding and succeeding unrepeated layers or caps. Thus both component counts agree, even when the replaced cell is the first or last of a group.
\end{proof}
It follows that one may truncate each constant height-band multiplicity to two. A winning strategy on this truncated word lifts to the actual column by extending a grouped occurrence using Lemma~\ref{lem:extension}, or replicating a lower-rank singleton recursively. If two retained occurrences are in different groups, extend either one within its own group. This supplies a uniform, arbitrary-length proof, not an extrapolation from finitely many tested lengths.

The fifteen interval orders, the parent-difference map and the truncated child word all depend on finitely many saturated affine signs. Sort $j,h,k$ as $(u,u+v,u+v+w)$ and split according to $u\le w$ or $u\ge w$. The three nonnegative free generators are $\min(u,w),|u-w|,v$. In either cone each signed subset sum of the three parameters has all coefficients of the same weak sign in these generators. This is checked by the 27 signed sums with coefficients in $\{-1,0,1\}$; apart from their sorted order, the only new wall is $w-u$. Clipping each free generator to 4 therefore preserves the value of each signed subset sum clipped to $[-4,4]$. The fourth weight 1 alters a difference by at most one, and the two indicators in the multiplicity difference \eqref{eq:childcut} alter it by at most another one. Thus the lexicographic interval order and all truncated multiplicities $\min(2,N)$ are preserved. Parent difference signs, the conditions of $P$, and the condition $h=1$ or $j\ge\min(h,k)$ are preserved as well. Equalities, zero generators, and the cone wall are included.

\begin{proposition}\label{prop:columns}
Every parameter in $P$ with $h=1$ or $j\ge\min(h,k)$ satisfies the hypothesis of Theorem~\ref{thm:stop}.
\end{proposition}
\begin{proof}
The finite saturated parameter certificate III contains 629 representatives in $P$, with 399 different signatures consisting of the endpoint order and fifteen truncated child words. For each signature construct the full reachable graph from all fifteen roots; label good individual masks and then perform the rank recursion of Section~\ref{sec:state} using consecutive subcolumns or lower-rank singletons. The exact test for each stored partition is: its consecutive intervals disjointly exhaust the truncated child indices; each group is either one lower-rank cell or a column interval with the good two-colour contact test of Section~\ref{sec:shrink}. Thus the certificate's ranks are sufficient for arbitrary initial natural depth. All 44,872 stored row partitions in the winning signatures pass this test. The complete rank result is
\begin{equation}\label{eq:columncounts}
\begin{array}{l|r}
\text{signatures}&399\\
\text{winning signatures}&322\\
\text{winning representatives}&507\\
\text{largest rank}&9
\end{array}
\end{equation}
The winning representatives are exactly those with $h=1$ or $j\ge\min(h,k)$. This is verified on the full clipped list, including the preserved defining inequalities, not inferred from a rectangular sampling range. Lemma~\ref{lem:extension} lifts every successful row partition to its true arbitrarily long column, and induction on the ranks yields the relative stopping property. A losing signature for this particular method does not assert nonball topology.
\end{proof}

\subsection{The remaining parameter wedge}
The exact complement of Proposition~\ref{prop:columns} inside $P$ is
\begin{equation}\label{eq:R}
R=\{k\ge2,\ h\ge2,\ 0\le j<\min(h,k),\ h\le j+k,\ \max(h,j)\ge k-1\}.
\end{equation}
Set $s=h-k$, $d_0=k-j$. Since $j\le k-1$ and $h>j$, this is $-1\le s\le j$, $d_0\ge1$, $h>j$, $h\ge2$. In particular throughout $R$ we have $a\le4c-5$. We use two- and three-generation groups inside each natural cell. This increases the finite local alphabet, but not the range of coarse ancestors for which a contact mask is being tested.

\paragraph{Group certification by shells.}
A finite same-level group can be verified to be a model ball by an order of its labels $u_1,\ldots,u_r$ such that each added cell's entire intersection with the earlier union is a nonempty proper disk in its boundary:
\begin{equation}\label{eq:shelling}
D_{u_i}\cap\bigcup_{m<i}D_{u_m}
=\bigcup_{m<i,\,u_m-u_i\in\mathcal N_Y}D_{\{u_i,u_m\}} .
\end{equation}
The equality follows from the full dual-face intersection relations. The intersection lies on the boundary of the earlier PL ball by disjoint interiors, and the disk is determined by the dual-cell face and complement connectivity tests. Gluing two balls along such a closed boundary disk yields a PL ball, using the PL disk chart and radial extension. This induction certifies the shape of the group separately from the ancestor-contact test. For independent finite geometric checks we may alternatively use the following model criterion. A finite set of vertices $S$ has a dual-cell union which is a PL regular neighbourhood of the induced subcomplex \cite{Hudson}. Indeed in each simplex, replacing its barycentre, when both colours occur, by the midpoint of the barycentres of its selected and unselected vertices, and extending linearly over barycentric flags, identifies the dual union with the superlevel neighbourhood of the affine function whose selected vertex values are one and others zero. That neighbourhood deformation retracts onto the selected subcomplex by normalizing the selected barycentric weights. The complement likewise retracts onto the complementary induced subcomplex. If both vertex graphs are connected and the induced complex has Euler characteristic 1, Alexander duality gives $H_2$ of the model neighbourhood zero over $\mathbb F_2$. It is a compact connected orientable PL three-manifold in $\mathbb R^3$ with nonempty boundary. The pair exact sequence and Poincare--Lefschetz duality identify $H_2(\partial N)$ with $H_3(N,\partial N)\cong\mathbb F_2$, so its boundary has one component. Doubling gives $\chi(\partial N)=2\chi(N)=2$. Thus the PL boundary is a sphere, and the PL Schoenflies theorem \cite{Alexander} gives the model ball. These checks do not use any as-yet-unproved actual solid.

\paragraph{Finite frontier for ordered sections.}
If a group is scanned one integer cross-section at a time, each exposing at most a fixed number of slots, its surface-face adjacencies occur only within a section or between consecutive sections. This is because a shared face edge comes from a true Kuhn triangle, whose labels differ by steps in $\mathcal N_Y$. A finite record therefore suffices: retain which slots belong to each current group, the equivalence classes of same-colour exposed-face ports already connected in prior sections, and whether each colour already has a sealed component with no port to the future. At the next section merge classes with the same actual face and along the exact local face adjacencies; pass forward only components with a port to the next section. Reject a branch if two components of the same colour have sealed, or one has sealed while another remains open. At closure accept exactly a connected interior colour and a connected or empty exterior colour (or an independently permitted lower-rank singleton). On each newly started group the first cell requires no attachment, and all subsequent added cells satisfy \eqref{eq:shelling}. By induction on sections this record tracks all and only the allowed shelling and two-colour conditions, since no future face connection can skip a section. A finite set of current records represents all permitted choices. Its transition for each prescribed section is inclusion-monotone. Acceptance is return to the empty frontier after all slots have been assigned exactly once; ungrouped slots must have lower rank. This is the finite transition rule used in the following certificates.

\paragraph{Affine repetition on an unbounded integer box.}
We repeatedly compare integer-affine expressions $A+\sum_iB_i n_i$ with $n_i\ge0$. To certify a sign on the whole box require the value at its base and every free slope to have that sign, allowing zeros; a strict sign at the base with weak same-sign slopes gives strictness throughout. Equality requires all coefficients zero. This determines the order of all cutpoints and hence the entire symbolic word, including multiplicities. Let $F$ be an inclusion-monotone finite frontiers transition and suppose a word repeats $A+\sum B_i n_i$ times, $B_i\ge0$. After the fixed $A$ applications let $S$ be the current reachable set. A certificate supplies $Q\subseteq S$ satisfying $Q\subseteq F^{B_i}(Q)$ for each free exponent. Then for all $n_i\ge0$, iterating the inclusions gives $Q\subseteq F^{\sum B_i n_i}(S)$. One obtains such a $Q$ by repeated intersection with the displayed images on a finite set. All stored inclusions are sufficient conditions; they do not incorrectly assume that all parameters give identical full reachable sets. When an actual fixed point or eventually periodic trajectory is used instead, the stored equality and period divisibility give the exact common set. In nested repeated words apply this induction from the innermost exponent outward, each time for the actual current set of frontiers. This permits arbitrary integral parameter values without extrapolation from a finite sample or treating different exponents as independent values of a shared parameter.

\subsection{The 337 non-diagonal boxes}\label{sec:boxes}
Two descendant generations of a natural tile have raw indices, after common translation,
\begin{equation}\label{eq:twogen}
(0,i,e-ci),\qquad 0\le i,e\le a
\end{equation}
with the additional exact digit restrictions \eqref{eq:childcut} applied in both generations. Split the third coordinate as $z=-cr+t$, $0\le t<c$. Then $i=r+q$, $e=cq+t$, and $0\le e\le a<4c$ leaves exactly the four possible slots $q=0,1,2,3$ before applying the digit restrictions. This is an exhaustive coordinate description, not a truncation of a larger search. For known parent interval $I$, cut the integer macro-row $r$ at values $L_S(I)-q$ (with the exterior bounds); within each row cut $t$ at $L_S(I_q)-cq$ and the boundary switch at 1, where $I_q$ is the corresponding first-generation interval. These cutpoints and the indicated slots are constant in their symbolic form between successive cutpoints, including the half-open endpoints. Reading successive macro-rows and the inner sections gives exactly a two-level concatenation of affine powers.

First take the three faces $j\ge1$, $s=-1,0,j$ of \eqref{eq:R}. Use $j,d_0=c-1-j$ as independent integers; on $s=-1$, the remaining inequality $h>j$ is exactly $d_0\ge2$, and on the other two faces $d_0\ge1$. For a two-generation row of \eqref{eq:twogen}, take a band offset $0\le o<c$, partition the second digit by $qc+o\le e<(q+1)c+o$ for $q=-1,0,1,2,3$, and within each band scan $i$ increasingly and $e$ decreasingly. Join exactly those consecutive entries whose $z=e-ci$ decreases by one and which are Kuhn neighbours; otherwise begin a new path. This decomposes the full allowed two-generation labels into induced paths (nonconsecutive vertices have $z$ differing by at least two). Each consecutive subpath gives a model ball by disk gluing. Use the frontier rule to partition each path into good consecutive subpaths and lower-rank singletons. Its local face ports are determined by the differences $d$ at a centre: two exterior faces across neighbouring path centres at displacement $u$ meet along an edge exactly when their outside labels coincide, so their directions are $d$ and $d-u$. The path choices and their transitions are finite. Scan the inner column and then the macro-row powers by the preceding affine repetition rule.

For the non-diagonal interior $1\le s<j$ set $u=j-s$. The independent integers are $s,u,d_0\ge1$. Split into the two disjoint cases
\begin{equation}\label{eq:boxcoords}
\begin{array}{c|c|c}
& (s,d_0)&\text{independent bounds}\\\hline
d_0\ge s&(x,x+y)&x,u\ge1,\ y\ge0\\
s>d_0&(x+y,x)&x,u,y\ge1
\end{array}
\end{equation}
where $j=s+u$, $c=j+d_0+1$, and $h=c-1+s$. Use the four-slot description above with one growing group containing at most two slots of each section. At each step enumerate the at most two possible attachment orders and verify \eqref{eq:shelling}. Adjacent sections can continue a group, or it can seal and a new group begin; unused slots require lower rank. Because all $z$ steps of the neighbour set have magnitude at most one, when reading the previous, current and next selected sections $A,B,F$, remove from each current centre's faces those pointing to $A\cup B\cup F$. The surviving directed crossing edges are exactly the true outer faces. Within the current section same-centre faces join if their lattice directions form a Kuhn triangle; distinct-centre faces join exactly when sharing the relevant outside endpoint and their inside endpoints form the required triangle. Across the next section, remap the ports by the actual slot displacement; merge matching components, and close components with no future port. This is the same exact frontier rule, with finite alphabet and the parent colours frozen through the depth-two descendant computation. It tests both the existence of a shelling and the relative ancestor contact, not a diagram of numerical approximants.

Certificate IV partitions the five parameter branches into disjoint integer boxes, each axis being a singleton or a ray starting at a specified integer. The five sets of data contain the following complete sums of states and successful repair rules:
\begin{equation}\label{eq:boxcounts}
\begin{array}{l|r|r|r|r}
\text{branch}&\text{boxes}&\text{states}&\text{repairs}&\text{max rank}\\\hline
s=-1&12&5620&2924&7\\
s=0&16&5619&2723&6\\
s=j&16&5400&2424&6\\
d_0\ge s&143&52390&24185&8\\
s>d_0&150&54950&25220&8\\\hline
&337&123979&57476&
\end{array}
\end{equation}
The sum of state counts over the boxes is $5620+5619+5400+52390+54950=123979$. Each stored repair specifies its state, strictly decreasing recursive rank, the chosen one- or two-generation rule, and the integer-affine cut/offset data. The certificate verifies every sign on the whole box, the exact word construction, every necessary frontier inclusion, and exhaustion of reachable states. The five families comprise 57,476 rules, not finite samples of points. On the two interior branches 562 and 550 of the successful repairs respectively use two generations. The independent geometric comparison reconstructs the face graphs directly from directed lattice edges and triangles, not only from the stored port equivalence classes.
For completeness, coverage of the boxes is certified separately. If a box has lower vector $b$ and free-coordinate set $F$, its generating function is
\begin{equation}\label{eq:boxgf}
 X^b\prod_{i\in F}(1-X_i)^{-1}.
\end{equation}
Use the common denominator over all axes in each branch. The five sums of the numerators are respectively the single initial monomials for the five full branch orthants. Thus the coefficient of every permitted integer point in the total is exactly one. An independent endpoint check uses all stored cutpoints and one point beyond the last cut in each free axis, where every predicate is constant. These are finite algebraic certificates of disjoint exhaustive covering, including coordinate boundaries and unbounded rays. Accordingly the stopping condition is proved for every $j\ge1$ in $R$.

\subsection{The odd diagonal ray}\label{sec:odd}
When $j=0$ in $R$, $h=k-1$ or $k$. The odd diagonal ray $a=b=2c-1$ has $(j,h,k)=(0,c-1,c-1)$. The case $c=1$ is a small anchor, and $c=2$ satisfies Proposition~\ref{prop:columns}; take $c\ge3$. In the two-generation coordinates \eqref{eq:twogen} write $z=-cr+t$, $0\le t<c$. Because $e\le2c-1$, there are only the two slots $q=0,1$, $i=r+q$, $e=cq+t$. Process the macro-rows $r$ increasingly, with $t$ decreasing within a row, so the section coordinate decreases by one. A group occupies one or two adjacent slots per consecutive section and continues only if there is a true neighbouring edge to its next section. Such a group is a model ball. In the one-slot addition its predecessors are one or two neighbouring cells with a disk attachment; in the two-slot addition the old/new occupied masks are among $01,10,11$, and the old slot origin relative to the new is either $-1$ or zero. The sixteen configurations with a connecting edge admit a disk-shelling order, verified by checking the attaching face set and its complement in the new cell's fourteen-face sphere (Certificate V). Nonconsecutive sections have no adjacency. Thus induction gives actual shelling, independent of the potentially unbounded group length.

The frontier may contain two open groups; take all disjoint slot assignments, allowing a group to grow across a next section or close if its two colours pass the contact test. Use the actual mask of each fine slot and the slot-origin differences in the local face ports, retaining all possible records as in the finite frontier construction. Required low-rank singletons or good groups cover every permitted slot exactly once. For the affine proof on $c\ge20$, the weights are $(0,c-1,c-1,1)$. The $r$ cutpoints include $L_J(I)-q$ for $q=0,1,2$ and the outer endpoint rows, thereby remembering the current and immediately adjacent sections. Given parent-slot states $J_q$, partition $t$ by $L_{J'}(J_q)-cq$ and that integer plus one, with $0,c-1$ separated. These are precisely the changes needed for consecutive section types. The cutpoints yield a two-level affine word; compare each pair of affine expressions at $c=20$ and check the slope has the same weak sign, which proves the exact order for all $c\ge20$. A repeated transition $F^{u c+v}$, $u>0$, is certified by reaching an actual fixed frontier set within $20u+v$ applications, including a final equality check if needed. Apply the same proof to the macro-row powers, treating each actual input set separately. Certificate V gives 72,591 valid affine comparisons, 198 unbounded inner powers and 42 unbounded outer powers. For the finitely many $3\le c<20$, exact full section words are used. In all cases the unaccepted reachable states after initial columns descend as $21,10,0$. Thus all natural states are assigned finite ranks on the whole odd ray. Direct independent geometric unpacking of the finite instances at $c=20,21$ verifies respectively 2,555 and 2,809 two-generation groups (largest group 398 and 440 cells), but uniformity follows from the affine exponent proof, not these samples.

\subsection{The even diagonal ray}\label{sec:even}
Now $a=b=2c-2$, so $h=c-2$, $j=0$. The two-generation strategy above does not suffice at every level. We use three descendants of a natural tile. The cases $c=2$ and $c=3$ belong respectively to the anchor and column cases; finite exact certificates cover $c=4,5$. For $c=6,7,8$ each complete graph from all fifteen root heights has 440 reachable states and 216 positive-rank states, with 204 one-generation and 12 three-generation repairs per parameter. These have exact digit indices, full exposed-face checks and independent induced-complex boundary-matrix checks. It remains to handle the whole ray $c\ge9$.

For three legal digits $d,e,f$ the relative raw coordinates are
\begin{equation}\label{eq:threecoords}
(x,y,z)=(d,e-cd,f-(2c-2)d-c(e-cd)),\qquad
z=Nd-ce+f,\qquad N=c^2-2c+2.
\end{equation}
Write $z=Nr+ct+s$, where $0\le ct+s<N$ and $0\le s<c$. Within a macro-row $r$, $t=0,\ldots,c-3$ has all $0\le s<c$, and $t=c-2$ has only $s=0,1$. Since $0\le f\le2c-2<N$ and $c(2c-2)<3N$, one has $0\le d-r\le3$. Solving the digit equation gives the following exhaustive twelve candidate slots:
\begin{equation}\label{eq:twelveslots}
\begin{split}
&i=0,1,2,3,\qquad p=0,1,2,\\
&d=r+i,\qquad e=(c-2)i-t+p,\qquad f=s-2i+cp,\\
&(x,y)=(r,-cr-t)+(i,-2i+p).
\end{split}
\end{equation}
The bound on $f$ and $-6\le s-2i\le c-1$ forces $0\le p\le2$ for $c\ge9$. For each slot check each of its three actual digits by \eqref{eq:childcut}; a single violation makes it absent. Along increasing $z$ the base increments in $(x,y)$ are $(0,0)$, $(0,-1)$ or $(1,-2)$, respectively at a normal section, the next $t$ value, or a new $r$. This gives the precise local-face displacements including all macro-boundaries. The two-generation word can also be represented in this section format using $z=e-cd=cr+s$, $d=-r+i,e=ci+s$, with $i=0,1$.

In this ray the four integer weights are $(0,c-2,c-1,1)$. For each parent interval $I$, the affine digit cuts $L_S(I)$ follow from the lexicographic words \eqref{eq:word}. To describe the entire symbolic triple word, cut the $r$ axis at all $L_S(I)-i$ (with two outer rows), so the first-generation interval at each slot is fixed. For a given first interval $I_d$, the second-digit thresholds occur at $t=(c-2)i+p-L_S(I_d)+1$; insert also $0,1,c-2,c-1$ to separate the final two short sections and the $t=0$ base jump. For fixed second interval $I_{de}$, cut the $s$ axis at $L_S(I_{de})+2i-cp$ and insert $0,1$ and its right endpoint $c$ or 2. In each resulting innermost open integer span the occupied slots, their new masks, the obligations and the local geometric increment are constant. All cutpoints are integral affine expressions in the same parameter $c$. Their relative order is proved by evaluation at $c=9$ with weak same-sign slopes (and coefficientwise equality where appropriate). All positive span lengths are affine integers with nonnegative slope. Hence the ordered word is a concatenation of three nested affine powers, with all boundary jumps retained.

The groups are now induced paths, one slot per section. Consecutive slots must be genuine neighbours, and nonconsecutive ones cannot meet. The consecutive path cells are thus a model ball by successive full-disk gluing. Up to two paths may remain simultaneously open; their slots must be distinct, and if the two paths share faces the faces are retained in each group's separate boundary with their actual ancestor colours. Use the frontier rule with separate same-colour component records for the paths. One may start, prolong, or close either path subject to its real local geometry and colour test; all slots not chosen for paths must be lower-rank singletons. No cost restriction is placed on a path's number of cells. At each symbol all choices are taken and their complete resulting set retained. Use the inclusion argument for affine powers proved above, innermost to outermost, with the \emph{same} $c$ throughout this triple word. The simultaneous lower bound on possible frontiers is valid for every $c\ge9$; if a final empty frontier belongs to it, the stopping partition exists for each parameter, not just for a particular length.

Certificate VI supplies the full rank proof for the 440 reachable states from all fifteen natural root heights. After the one-generation column recursion, 34 states remain. With the three-generation two-path rule and the renewed availability of one-generation rules after new low ranks are certified, the unresolved counts are $34,24,0$. There are 216 positive-rank rules: 14 of them use three generations. The complete symbolic certificate checks 2,049,296 affine comparisons and respectively 3,181, 592 and 152 unbounded inner, middle and outer exponents; every rule refers only to ranks available at the start of its iteration. An independent face-incidence reconstruction in three adjacent sections checks all 1,925 actual inputs to the local transitions, with 1,186 continuations and 739 rejected. The two computations agree item by item. This gives the same full set of winning states for the whole ray. The additional independent finite recoveries at $c=9,10$ reconstruct all 440 states and all 216 positive rules from exact greedy indices (202 first-generation and 14 third-generation); the group counts are 489 and 521, with 11,134 and 15,014 complete disk attachments respectively. These recoveries corroborate the geometry; the three nested universal affine proofs, rather than finite values of $c$, certify the unbounded ray.

\begin{corollary}\label{cor:stopP}
Every parameter in $P$ satisfies Theorem~\ref{thm:stop}.
\end{corollary}
\begin{proof}
The column certificate proves Proposition~\ref{prop:columns}. Its exact remainder \eqref{eq:R} has either $j\ge1$, exhausted by the 337 boxes, or $j=0$, where $h=k$ or $h=k-1$. These are precisely the odd and even diagonal rays, proved above with their finite low ends. All the certificates assign ranks to the complete natural reachable states from all root types. Therefore the relative stopping condition holds throughout $P$, and Theorems~\ref{thm:sphere} and~\ref{thm:stop} give Theorem~\ref{thm:geometry}.
\end{proof}

\section{The two diagonal anchors}\label{sec:anchors}

The previous sections concern the region $P$, where $b>c$. Neither the fourteen-neighbour theorem nor the stopping certificates for that region are applied to the two small diagonal cases. We treat the entire central tile, as in \eqref{eq:substitution}, in each case.

\subsection{The parameter (1,1,1)}
For the Tetranacci substitution the intrinsic closed-three-ball theorem was proved in \cite{LiuTetranacci}. To identify its object, let $r=\beta^{-1}$, so $r+r^2+r^3+r^4=1$, and put $p=(r,r^2,r^3,r^4)$, $E=\{x\in\mathbb R^4:\sum x_i=0\}$. The previously used projection is
\begin{equation}\label{eq:anchor1proj}
 Qx=x-\Big(\sum_{i=1}^{4}x_i\Big)p.
\end{equation}
Since $Mp=\beta p$, both $Q$ and our stable projection $\pi$ have kernel $\mathbb Rp$. Thus $\pi|_E$ is a linear isomorphism onto the contracting space and $\pi Q=\pi$. This isomorphism carries each projected prefix-count vector, hence its entire closure, to our $K_{1,1,1}$. Equally, the allowable finite digit streams in either construction are exactly the binary words avoiding $1111$; padding by zero gives the same compact infinite-address image. The cited intrinsic ball theorem therefore applies to the identical set, under the indicated linear change of coordinates.

For completeness, we give a finite-contact proof of this anchor which does not require importing the earlier geometric construction. First we establish the common periodic tiling and carry bound for both diagonal anchors.

Write $m=a=b=c\in\{1,2\}$ and let $t_i=\beta^i-m\sum_{j<i}\beta^j$ for $0\le i\le3$. The left-limit orbit of the greedy map at 1 consists of $t_0=1,t_1,t_2,t_3=\beta^{-1}$, then returns to 1. These are strictly decreasing and form a triangular unimodular integral basis in the power basis of $\beta$. Since $\ell(e_{i+1})=t_i$, the module generated by all $t_i-t_0$ is exactly the image under $\ell$ of the zero-sum integral lattice, of rank three. This is the quotient-mapping condition (QM) in the periodic tiling theorem of Minervino--Steiner \cite[Theorem 4]{MinervinoSteiner}. Together with property (F) and the unit condition it gives the genuine onefold lattice tiling by all translates $K+\lambda$, where $\lambda\in\Lambda=\pi\{q\in\mathbb Z^4:\sum q_i=0\}$. The tile is compact regular closed. Distinct translates have disjoint interiors; all contacts with nonzero lattice translates are contained in the true boundary.

For $m=1$ the unrestricted binary digit series equals the legal-address tile: in a finite run with four or more consecutive ones, replace the last four ones at the high-power end by the single one at the immediately following zero, using $H^4=I+H+H^2+H^3$. The digit sum decreases by three. The process terminates in a legal word, and closure and compactness give the equality for infinite series. More generally for either $m$, a forbidden nonzero digit followed by three maximal digits can be normalized. Choose the three maximal digits at the high-power end of their maximal run, with their positive preceding digit $d$ and a following digit $e<m$ (append zero if necessary). The replacement is $(d,m,m,m,e)\mapsto(d-1,0,0,0,e+1)$, from $H^4=I+mH+mH^2+mH^3$. Its digit sum decreases by $3m$. Iteration terminates, so the unrestricted digits $0,\ldots,m$ also represent the same tile for $m=2$. The genuine greedy subdivision retains the restricted language; the free representation is used only for complete contact equations.

For the diagonal carry step $S_\delta(q)=(q_2,q_3,q_4,q_1-m(q_2+q_3+q_4)+\delta)$, let $r=q_2+q_3+q_4$ and $E(q)=\sum q_i^2-(\sum q_i)^2$. Direct subtraction gives
\begin{equation}\label{eq:anchor-energy}
 E(S_\delta q)-E(q)=2r(mr-\delta)\ge0,\qquad |\delta|\le m.
\end{equation}
Any bounded integer comparison is eventually flat. If $r\ne0$ at a flat step, then $\delta=mr$, $r=\pm1$, and the queue merely rotates with unchanged sum $S=\sum q_i$. If $r=0$, the first entry equals $S$ and is replaced by $S+\delta$ at the end: this is a change of marked entry, while the three remaining entries are a fixed multiset of integers of sum zero. For $m=1$ every flat step can also occur as an $m=2$ flat step with the same resulting vector (double the rotation input, leave a marking input unchanged). It suffices to bound late flat energy for $m=2$. If no more marking steps occur, each rotating entry is $S\pm1$. For $k$ entries $S+1$, their sum gives $3S=4-2k$, $0\le k\le4$, whence $S=0,k=2$ and $E=4$. If infinitely many marking steps occur, denote the three fixed entries by $x\le y\le z$, of sum zero. If their span is at least three, every new successful marker must be one of these values: otherwise all three entries have to rotate before another marking step, forcing all to be within one of the marker. The marking jumps have absolute size at most two. A gap of size at least three between consecutive inventory values cannot be crossed by marking, nor can rotation process the entire other group of values. Hence both gaps are at most two. Integrality and zero sum make $(-2,0,2)$ the only remaining inventory of span at least three: gaps $(1,2)$ or $(2,1)$ give nonintegral mean. For $(-2,0,2)$ no distinct value can rotate past the marker, so successive marking steps cycle through the three fixed entries; a jump of magnitude four is forced. This is impossible. Thus the span is at most two, and the only inventories are $(0,0,0)$ and $(-1,0,1)$, of energies zero and two. Monotonicity now gives $E\le4$ along every bounded comparison for both diagonal parameters.

In the rest of this subsection take $m=1$. All possible nonzero central neighbours have zero coordinate sum and energy two or four: the twelve roots $e_i-e_j$ and the six vectors with two entries $+1$ and two entries $-1$. Define the exact joint contact
\begin{equation}\label{eq:anchorjoint}
 T(Q)=\bigcap_{q\in Q}(K+\pi q).
\end{equation}
Normalize a finite label family by subtracting its lexicographically least element. From zero and the eighteen initial neighbours, close all $S_\delta$ transitions for $\delta=-1,0,1$ subject to $E\le4$, then remove states without infinite continuation. There are 69 candidate carries and 37 productive carries. All normalized cliques in the productive difference graph give 318 candidate joint states. For each state $Q$ take every binary digit assignment $d$ on its labels; normalize $\{S_{d(q)}q:q\in Q\}=Q_j+w$. This gives the exact branch $H(T(Q_j)+\pi w)$. The 318 states remain productive, with 606 distinct branches. Boundedness and summable contraction show that the productive infinite paths give actual common points, and conversely every common point gives such a path using the unrestricted binary series. Joint states can be numbered by cardinality and then lexicographically, beginning with zero.

A finite rational point certificate is obtained by choosing one branch for each state and solving its eventual affine cycle over $\mathbb Q^4$. Discard a candidate if any branch equality fails, or if it depends on a discarded state, until stable. Injectivity of $\pi$ on rational vectors ensures these are exact tests. For a retained state, every branch maps its proposed singleton into the same point; uniqueness of the compact contracting fixed-point system proves equality. States whose children are already finite are then evaluated by their full finite union. There are 221 singleton and twelve double-point types. This calculation also restarts the carry closure for all subsequent intersection queries, confirming that no additional productive differences are needed. For intersections of any two translated appearances, take the union of the two shifted label families, normalize and retain the resulting shift; this is the whole intersection.

The twelve recursive arc types are $28,32,33,46,48,49$, $58,70,72,74,76,84$, together with eight auxiliary types $21,23,25,38$, $45,67,69,83$. The nontrivial chains, in their endpoint order, are
\begin{equation}\label{eq:anchorarcs}
 \begin{array}{ll}
 28\longrightarrow48,49,48,&46\longrightarrow70,76,70,\\
 21\longrightarrow32,38,&45\longrightarrow69,74.
 \end{array}
\end{equation}
Other retained arc equations have a single arc child. All omitted finite branches lie in the retained arcs by the exact joint intersection test. Consecutive-child intersections furnish single-point junctions. Solving these junctions in rational coordinates and propagating in the one-child equations and outer ends of the chains gives two distinct endpoints for each type; the junctions use precisely the interior ends. No one-child cycle persists indefinitely without a genuine subdivision. The compatible interval construction, with true mesh tending to zero by contraction, as in the preceding boundary proof, now gives actual arcs with their indicated endpoints.

For the central root contacts $F_{uv}=T(\{0,e_u-e_v\})$, enumerate their 4,095 nonempty subfamilies. Exactly 4,009 intersections are empty, 50 are single points, 24 are arcs, and 12 are the individual root contacts. There are fourteen distinct vertices indexed by nonempty proper subsets $S\subset\{1,2,3,4\}$. A vertex belongs to $F_{uv}$ precisely for $u\in S,v\notin S$. The six energy-four neighbours meet at exactly the six corresponding vertices with $|S|=2$. These claims follow by the joint label-union test and the exact point and arc endpoint identities.

The ten disk types are $2,5,6,7,10,11,13,14,15,16$. Of these the six positive central root faces are $2,5,7,10,14,16$, and the four auxiliary types are single affine copies along $6\to13\to10,\ 11\to14,\ 15\to5$. The only three-piece replacements have two outer copies with shifts $0,e_4$ and a middle copy of shift zero, and the following seam types:
\begin{equation}\label{eq:anchorfacedisk}
 \begin{array}{c|c|c|c}
 Parent&Outer&Middle&Seams\\\hline
 2&5,5&6&45,21\\
 5&10,10&11&67,23\\
 7&14,14&15&83,25
 \end{array}
\end{equation}
The outer type-2 pieces meet only at the two common seam endpoints; the other two outer pairs are disjoint. Thus in type 2 the two distinct attaching arcs share both endpoints, and this point contact is included in disk gluing. The remaining central rules are $10\to16,14\to7,16\to2$. The exact perimeter test expands the true arc lists at common depths three, two, and two for the three rows. Each next arc label and shift are obtained by $(i,w)\mapsto(j,M^{-1}w+u)$ for the branch $(j,u)$. The child perimeter lengths are respectively $(8,8,4),(4,4,4),(4,4,4)$. Every repeated arc is exactly an expanded internal seam; all arcs of multiplicity one are precisely the parent perimeters, of lengths $12,8,8$. The three single-child central equations give four-arc identities at depth one. These checks include the two exceptional shared endpoints. There are no extra contacts. Abstract disk patches glued along the completed boundary arcs therefore give a disk subdivision relative to the prescribed perimeter of each parent. The whole root-face incidence is the closed surface of the rhombic dodecahedron: the labelled faces and vertices above give $F=12,E=24,V=14$, with all vertex links circular. Place the finite disk models on this sphere, match the arc and point skeletons, and repeat the compatible boundary subdivision and Moore argument of Section~\ref{sec:boundary}. The true mesh tends to zero. It follows that every root face is a disk and the complete actual boundary of $K$ is a sphere.

Finally, the four genuine prefix maps are
\begin{equation}\label{eq:anchor-four}
 G_i(x)=\sum_{t<i}H^tv+H^{i+1}x,\qquad i=0,1,2,3.
\end{equation}
Their prefixes are $0,10,110,1110$; they give the disjoint-interior decomposition of $K$. Let $P_i=G_i(K)$. For $i<j$, complete comparison at the differing digit starts with $-e_4$, continues with $S_{d-1}$ for $i<t<j$, and ends with $S_d$, trying both binary external choices throughout. After re-closing the carries from those queries, the resulting true contact is
\begin{equation}\label{eq:anchor-fourcontact}
 G_j^{-1}(P_i\cap P_j)=\bigcup_{u>s}F_{u,s},
 \qquad s=4-j+i.
\end{equation}
Every extra finite contact is absorbed in this union. The attachment regions for the incoming pieces $j=1,2,3$ consist of one, three and six root rhombi respectively; the three are a chain and the six form the visible side of the convex rhombic dodecahedron for a strictly increasing generic coordinate direction. They are disks. Their images lie on the boundary of the previous abstract union: the face interiors incident to just one earlier piece are dense in the attaching region, and the full intersection identities prevent any interior seam identification. Thus the four model balls can successively be attached along boundary disks; their outer sphere maps onto the true $\partial K$ by the dense single-piece argument used for the seven-piece model below. All models are PL before the prescribed outer chart extension. No actual solid shape has been assumed.

For an ancestor contact mask $R$, initialize with all eighteen neighbours. Under child $i$, apply $S_{d-1}$ for its $i$ initial ones, then $S_d$ for the final zero, independently trying both binary external digits and keeping all productive labels. This is exactly the normalized pullback of the ancestor contact, with the union of sets $T(\{0,q\})$ for $q\in R$. The full calculation has 41 candidate exterior labels (24 productive among them), 118 reachable masks, 3,580 nonempty families and 127 joint types. Each of those joint types is directly a proved disk, arc, or finite point set; no unresolved Euler recursion is used. In the connectivity calculation separate each of the two points in a double-point state. The resulting table is
\begin{equation}\label{eq:anchor-mask111}
 \begin{array}{c|rrrrrr}
 b_0&0&1&2&3&4&1\\
 \chi&0&1&2&3&4&2\\\hline
 \#&1&104&8&3&1&1
 \end{array}
\end{equation}
The unique full sphere is the root. Numbering masks by breadth first, starting at zero, with children visited in order $0,1,2,3$, the only bad-to-bad edges are
\begin{equation}\label{eq:anchor-dag111}
 \begin{gathered}
 5\to14\to35\to66,\qquad20\to48,\qquad26\to48,\\
 48\to66,\qquad79\to48,\qquad79\to101.
 \end{gathered}
\end{equation}
The other bad vertices $0,31,53,76$ have no bad successor. The thirteen bad masks have ranks $1,2,3,4$ with multiplicities $6,2,4,1$. Proper nonempty good masks are connected, have Euler characteristic one by finite closed-cover Mayer--Vietoris, and do not separate the proved sphere, by the Alexander-duality argument given below. The first-good cutset after a forced subdivision has depth at most five. The four-piece relative model and the fixed-earlier-skeleton argument of Section~\ref{sec:shrink}, restarting at each current natural parent, establish the intrinsic closed-three-ball conclusion for $K_{1,1,1}$. This finishes a second proof of the exact anchor.

\subsection{The parameter (2,2,2): the boundary of a tail}
Here write $H$ for the contracting linear map, $v=\pi(e_1)$, and $L=L_3$ for the shortest greedy tail, with $K=K_{2,2,2}$. The actual tail decomposition, with pairwise disjoint interiors, is
\begin{equation}\label{eq:k42tail}
 \begin{gathered}
 \tau_j=2\sum_{r=0}^{j-1}H^rv,\qquad
 K=\bigcup_{j=0}^3(\tau_j+H^jL),\\
 L_1=\bigcup_{j=0}^2(\tau_j+H^jL),\qquad
 L=HK\cup(v+HL_1)=K\cap(K-v).
 \end{gathered}
\end{equation}
The last equality is the complete greedy carry intersection, not just an inclusion (one may equivalently use the carry state $T_{17}=L+v$). These sets are regular closed with nonempty interiors. Consequently the full boundary, not just a subset of it, is
\begin{equation}\label{eq:k42boundary}
 \partial L=(\partial K\cap(K-v))\cup(K\cap(\partial K-v)).
\end{equation}
Indeed an interior point of the intersection is interior to both factors, while a point of either factor's boundary which belongs to the other cannot be interior to the intersection. Regular closure ensures that no additional lower-dimensional component is omitted.

The integer carry bound in this parameter is $E(q)=\sum q_i^2-(\sum q_i)^2\le4$. The central neighbours are the twelve root differences and six two-positive two-negative differences. To obtain all contacts in \eqref{eq:k42boundary}, use each of the eighteen neighbours on both sides. After absorption of redundant lower-dimensional contacts into the retained sets, the eighteen retained boundary cover sets admit a one-level atomic cover by thirty affine images of the ten established disk types. These ten types are the six central states and four auxiliary states in the complete 318-state joint carry system (722 distinct branches). Their boundary circles consist of the proved twelve recursively defined arc types and twenty-two supplementary arc types. Each endpoint is an exact element of $\mathbb Q[t]/(t^4-2t^3-2t^2-2t-1)$. The full perimeter and interior matches for the ten types are given by their 28 daughter occurrences and 18 attaching arcs, so the disk conclusion uses the same recursive boundary argument as in Section~\ref{sec:boundary}.

In particular the eighteen original cover sets need not have been proved individually to be disks. Their exact atomic expansion is the relevant input. Delete the six atomic disks contained in the union of the others, retaining twenty-four; their two-dimensional interiors are disjoint. The joint carry closure verifies all pair intersections, all arc endpoint identities and every finite point contact, including the 1,746 previously absent queries (all empty). Every disk's full perimeter is covered by the arc contacts, each edge belongs to exactly two faces, every vertex link is one circle, and the face adjacency graph is connected. The resulting true boundary cellulation has
\begin{equation}\label{eq:k42sphere}
 V=26,\quad E=48,\quad F=24,\quad V-E+F=2.
\end{equation}
The degrees are $3,4,5$ with multiplicities $12,10,4$, and face lengths are $2,4,5$ with multiplicities $2,18,4$. Both sums of degrees equal $96$. The surface-classification theorem now gives $\partial L\cong S^2$. The two digons consist of distinct actual arcs; identifying their edges would change the surface.

\subsection{A genuine seven-piece model}
By \eqref{eq:k42tail} the tail has seven affine children, numbered in the following order:
\begin{equation}\label{eq:k42seven}
 P_{d,j}=dv+H\tau_j+H^{j+1}L,\qquad
 (d,j)=(0,0),(0,1),(0,2),(0,3),(1,0),(1,1),(1,2).
\end{equation}
The seven are complete copies of $L$. Their free prefixes are $0,02,022,0222,1,12,122$. In particular $P_0\cup P_1\cup P_2\cup P_3=HK$. Using the full joint equations at the common scale $H^4$ gives respectively $69,15,5,1,69,15,5$ terms. Applying the carry bound to every integer query and eliminating nonproductive states gives $81$ candidate carries, $37$ productive carries and $134$ productive joint states for the pair queries. The pair shellings keep exactly the following full disk contacts; all remaining nine pairs are empty. The entries count constituent disk pieces at scale $H^4$, not neighbours.
\begin{equation}\label{eq:k42pairs}
 \begin{array}{c|rrrrrr}
 ij&01&02&03&12&13&23\\\hline
 \#&5&4&3&1&2&1\\
 ij&04&05&06&45&46&56\\\hline
 \#&17&16&7&5&4&1
 \end{array}
\end{equation}
Each shelling begins with a disk and attaches a closed disk along a single nondegenerate boundary arc, avoiding the interiors of previously glued seams. Every surplus point and arc lies in the retained disk union. The joining arc lies on the boundary of the old union: an interior point of that union lying on the boundary of an individual cell belongs to two or more cells, and outside the relative interiors of their old seam arcs such points form a finite set. The attaching arc cannot have a nonempty open subset contained in that finite set. Thus induction using planar disk gluing proves that each complete contact is a disk. Two extra singleton states and all 323 absent pair-shelling queries are explicitly resolved; after the energy test 106 require the new carry closure, which excludes them. A separate full higher-contact closure includes one extra finite state and excludes all 1,752 absent lookups, 226 after the initial bound. There are exactly eight nonempty triple contacts, all closed arcs, and two nonempty quadruple contacts, both points:
\begin{equation}\label{eq:k42higher}
 012,\ 013,\ 023,\ 123,\ 045,\ 046,\ 056,\ 456;
 \qquad 0123,\ 0456 .
\end{equation}
The four triple arcs in each group have the corresponding quadruple point as common endpoint, and their other endpoints are pairwise distinct. No five-fold contact occurs. This verifies the full incidence, including all lower-dimensional appendages.

Now take seven \emph{abstract} three-balls $B_i$, whose boundaries are identified with the actual spheres $\partial P_i$. Glue them according to \eqref{eq:k42pairs}--\eqref{eq:k42higher}. First unite $B_1,B_2$ along their disk, then attach $B_3$ along the disk formed from the two appropriate faces sharing the triple arc. The interface of this combined ball with $B_0$ is the union of three disks sharing the three prescribed arcs in a star, with common endpoint and distinct outer endpoints. Sequential disk gluing gives one disk. None of its faces is swallowed into the combined ball's interior: their old seam intersections lie in the relevant boundaries, and the only point at an interior seam endpoint is the prescribed quadruple intersection. The same reasoning applies to $B_4,B_5,B_6$. The two resulting interfaces on $\partial B_0$ are disjoint. Attaching the two groups to $B_0$ therefore gives a three-ball. Compatible triangulation of the finite disk-and-arc network, and coning, give a PL model with tame child spheres. The quotient of its child boundary spheres has exactly the same identifications as the union of actual child boundary spheres. On the model outer sphere, points lying in only one child face form a dense set; their true images lie in $\partial L$. The entire outer model sphere thus maps into $\partial L$. Since the latter is itself a sphere, invariance of domain and compactness show the image is all of it. Composing with a radial extension of a sphere self-homeomorphism permits any prescribed outer-boundary chart. This proves the relative model-extension lemma for the seven-piece decomposition without assuming $L$ is a solid ball.

\subsection{Ancestor contacts: the nonseparation criterion}
For a positive-length word $w$ of the seven maps let $f_w$ denote its affine map and define the normalized contact in the genuine child sphere by
\begin{equation}\label{eq:k42ancestor}
 U_w=f_w^{-1}(f_w(L)\cap\partial L)\subset\partial L.
\end{equation}
A good state is empty or connected and nonseparating in this sphere. To calculate the invariant of the complete contact, keep all joint intersections, not just the pair graph. For the shifted tail $T=T_{17}$, all productive labels satisfy the two carry bounds $E(q)\le4$ and $E(q-e_1)\le4$. The exact seven-map recursion yields 57 candidate labels, 29 productive, 186 reachable masks, and a 55-carry joint system with 1,166 productive joint states. The masks use 4,878 nonempty joint families, or 703 distinct joint states. Finite point sets number 852 (821 singletons, 30 two-point sets and one three-point set). Each reported connected state is checked by connected face pieces and their genuine intersection graph; Euler characteristic alone is not used to infer connectedness.

Here is a useful correction to the base of the Euler calculation. Of the eighteen boundary cover sets used above, twelve are explicitly identified with earlier disks; for the remaining six one must not assume a disk identification. Expand them into the established disks and genuine intersections. The indices in the frozen joint system, number of disk pieces, sum of the Euler characteristics of pair intersections and sum of those of triple intersections are as follows; all higher terms vanish. The entry $2$ in an intersection is a genuine two-point set, not an arc.
\begin{equation}\label{eq:k42six}
 \begin{array}{c|r|r|r|r}
 \text{joint state}&\#&\sum_{i<j}\chi_{ij}&\sum_{i<j<k}\chi_{ijk}&\chi\\\hline
 154&4&5&2&1\\
 156&4&3&0&1\\
 158&4&3&0&1\\
 90 &4&3&0&1\\
 74 &4&3&0&1\\
 48 &4&5&2&1
 \end{array}
\end{equation}
The nonempty pair graphs of these six covers are connected (in zero-based piece numbering their edges are respectively $01,02,12,13$; $02,12,13$; $02,12,13$; $02,03,13$; $02,03,13$; $01,02,03,13$). The only nonempty triple intersections are $012$ for 154 and $013$ for 48, each with two points. Thus both connectedness and the displayed Euler values have separate finite proofs. For the full system remove the six states from the list of inputs: the 965 actual base states are 852 finite point sets and 113 known disks or arcs. For every needed state expand all its true branches and recursively all their nonempty joint intersections, before any Euler cancellation. There are 80 initially unknown intersection states, whose entire dependency closure consists of 88 additional states; the dependency graph is acyclic of height two. Consequently finite closed-cover \v{C}ech Mayer--Vietoris, first on intersections and then on unions, proves finite-dimensional cohomology and the full Euler calculation by finite induction, yielding exactly the same values as the original mask table.

Every positive-length genuine contact $U_w$ is a compact proper subset of the known sphere $\partial L\cong S^2$; the unique state for the whole sphere is the empty address, which has no incoming edge. Properness is certified by the complete contact masks and the invariant table below. For such a proper subset $\check H^2(U_w;\mathbb Q)=0$. Its finite-dimensional cohomology is ensured by the preceding induction. If it is connected and has $\chi=1$, its first \v{C}ech cohomology vanishes. Alexander duality \cite[Section 3.3]{Hatcher} yields
\begin{equation}\label{eq:k42dual}
 \widetilde H_0(S^2\setminus U_w;\mathbb Q)
       \cong \check H^1(U_w;\mathbb Q)=0.
\end{equation}
Hence the complement is connected (it is an open subset of a sphere). This is the precise nonseparation needed by Bing. There is no assumption that a connected set of Euler characteristic one is a disk, and no need to impose a PL structure on the actual contact. The complete good/bad table is
\begin{equation}\label{eq:k42ranktable}
 \begin{array}{c|rrrrrrr}
 b_0&0&1&1&2&3&4&1\\
 \chi&0&1&0&2&3&4&2\\\hline
 \#&1&132&5&34&12&1&1
 \end{array}
\end{equation}
There are 133 good masks; the other 53 induce an acyclic directed graph with largest bad rank 9. For a bad mask its rank is one plus the largest rank of a bad child, with maximum over the empty set zero. A good mask has bad children of rank at most 8. The initial full sphere has rank 9 and no incoming edge. Beginning either at the root or after forcing one more subdivision, every branch reaches a good state within at most nine steps. The finite data record the complete rank calculation, not just a simulation of chosen paths.

\subsection{Shrinking and filling the tail}
For clarity we give the final quantifiers. Fix any natural ancestor. Its relative seven-map masks are the identical system just studied. Starting with any natural subdivision, refine all leaves at least once, then stop each branch at its first good relative mask. The rank proof gives a finite complete stopping cutset. Repeat to obtain nested finite cutsets whose minimum word lengths tend to infinity. The abstract seven-ball extension established above builds corresponding compatible model skeletons, relative to the prescribed outer boundary. At any fixed earlier cutset $i$ write $S_i$ for the entire actual skeleton and $h_i(S_i)=T_i$ for the model skeleton, where $h_i$ is their fixed homeomorphism. At every later cutset, for corresponding actual and model closed atoms $L_w,B_w$, one has exactly
\begin{equation}\label{eq:k42oldwall}
 B_w\cap T_i=h_i(L_w\cap S_i).
\end{equation}
This follows on a common finer natural skeleton, by the same argument as \eqref{eq:oldwall}: old boundary points cannot become ambient interior points of a contained descendant. Contraction and uniform continuity of the fixed $h_i$ supply the uniform old-skeleton diameter condition. All other Bing hypotheses hold in the tame model, by the good contact criterion, refinement and fixed exterior. Apply shrinking separately inside each current natural parent, relative to its own boundary. Each local homeomorphism fixes this boundary pointwise, preserving all older identifications. At the end of a phase choose a sufficiently deep common natural level (subcells lie in the now small stopping blocks); then restart the procedure inside every natural parent at that level. Thus both actual and model natural meshes tend to zero. The nested compact address-chain argument in Section~\ref{sec:shrink} gives an actual homeomorphism of $L$ with the model three-ball, and not merely a boundary equivalence. Finally $HK=P_0\cup P_1\cup P_2\cup P_3$. These four actual pieces are now balls, and their genuine disk interfaces permit the finite gluing already proved. Hence $HK$ and, by invertibility of $H$, $K$ are intrinsically closed three-balls.

\section{Completion of the classification}\label{sec:completion}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The integer parameter partition in \eqref{eq:bad}--\eqref{eq:P} exhausts the monotone cone. In $\mathcal D$ the explicit periodic-address constructions and complete source separation from Section~\ref{sec:negative} prove the asserted local failure of both manifold properties. In $P$ the boundary classification of Section~\ref{sec:boundary} and the complete stopping proof of Sections~\ref{sec:shrink}--\ref{sec:certificates} produce actual closed three-balls. Section~\ref{sec:anchors} proves the two remaining intrinsic ball cases.

If an embedded compact set $K\subset \mathbb R^3$ is homeomorphic to a standard closed three-ball, its ambient boundary corresponds exactly to the intrinsic sphere. Indeed, the image of the open standard ball is open by invariance of domain. Conversely, the inverse maps any open subset of the interior of $K$ openly into $\mathbb R^3$, so its image lies in the interior of the standard ball. The remaining points are therefore exactly the ambient boundary, since $K$ is closed. This proves the boundary assertion also at the two anchors. No ambient tameness conclusion for the anchors is required. All equivalences follow.
\end{proof}

The classification concerns the whole central tile in stable dimension three and all monotone integer triples, including arbitrarily large parameters. Its separate boundary and body arguments are essential. In particular, neither an image of a tile, a finite-depth neighbour graph by itself, nor an assertion that a spherical boundary fills a ball suffices for the classification.

\section*{Acknowledgments}
The authors thank ChatGPT and Codex for assistance with mathematical exploration, checking the finite certificates, and preparation of the manuscript.

\end{document}